\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=\textup{(\arabic*)},topsep=3pt,itemsep=1pt,parsep=0pt}
\title{On second sound in germanium crystals}
\author{Teo and Opus}
\date{}

\begin{document}
\maketitle
\begin{abstract}
When the surface of a germanium crystal is heated by a laser whose intensity oscillates, the temperature of the surface oscillates too, with a delay. In 2021 Beardo et al.\ found that, at high frequencies, this delay is smaller than the one predicted by the heat equation, and interpreted this as second sound, meaning heat propagating as a wave. This was questioned by Huberman, Zhang and Abou Haibeh, by using the theory of phonons, and a criterion of Hardy. At long wavelengths, we prove that the delay drops below the classical value for any crystal, if the heat enters close enough to the surface, with a sharp constant coming from $\sqrt{17}$. This delay determines the conductivity at all frequencies, but cannot decide the criterion of Hardy. Then we study the heated surface, by taking into account the free flight of the phonons, for surfaces which are mirrors, or which are rough, with exact formulas in both cases. Regarding the waves, meaning the oscillating modes which are separated from the free flight, we prove that they never exist in the relaxation time approximation, for an isotropic gas of dimension 2 or more. In the simplest model where a part $\rho$ of the collisions conserve the momentum, we prove that they exist precisely when $\rho$ is bigger than an explicit number, depending on the dimension, which is 0 in dimension 2, and about 14.5\% in dimension 3. We compute as well the critical wavelength above which the amplitude of a thermal grating stays positive, which is 4 mean free paths in dimension 3, for $\rho=0$, and which increases with $\rho$. Finally, we compute the phonons of germanium. At 50 K and 100 MHz, for a mirror surface, for a heated spot having the size used in the experiments, and with rates proportional to the square of the frequency, they give a delay of about $33^\circ$, while the telegraph equation, with the published constants, gives about $13^\circ$.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}\renewcommand{\numberline}[1]{\makebox[2em][l]{#1}}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

In a crystal which is not a metal, the heat is carried by phonons, which are the quanta of sound. Most of the time the heat diffuses, following the equation of Fourier, but under special conditions it can propagate as a wave, called second sound. This was first seen in helium, then in solid helium \cite{abf} and in very pure crystals of sodium fluoride \cite{jwm}, at low temperatures, and more recently in graphite \cite{hea}. When the phonons collide with each other without losing their total momentum, they behave as a gas, and second sound is the sound of this gas \cite{gkr}.

Germanium does not look like a good candidate for this, because most of the collisions destroy the momentum. However, Beardo et al.\ reported in \cite{bea} second sound in germanium, between 7 K and the room temperature, by using a different method. They heat the surface with a laser whose intensity oscillates with frequency $f$, going up to 200 MHz, and measure the oscillation of the temperature of the surface. For the equation of Fourier the temperature is delayed by $1/8$ of a period, which means a phase of $45^\circ$, or a bit more if the heat enters inside the crystal. What they found at high frequencies is a smaller delay, described by the telegraph equation
$$\tau\frac{\partial^2T}{\partial t^2}+\frac{\partial T}{\partial t}=\alpha\frac{\partial^2T}{\partial z^2}$$
whose solutions are damped waves, with speed $\sqrt{\alpha/\tau}$. On the other hand Huberman, Zhang and Abou Haibeh computed in \cite{hzh} the collisions of the phonons in germanium, and found that a criterion of Hardy \cite{har}, for the existence of second sound, is not satisfied. They found too that the simplest theory of phonons, when solved numerically, gives a similar delay, and they asked for a more convincing test.

Our purpose here is to see what can be proved. We use the linear theory of phonons, where a crystal is described by a finite set $X$ of modes, with weights given by the heat capacity, with velocities $v$ in the direction orthogonal to the surface, and with a positive matrix $\Omega$ for the collisions. Each mode $x$ has an opposite mode $\bar{x}$, having velocity $v(\bar{x})=-v(x)$, and $\Omega$ is invariant under $x\to\bar{x}$. The functions on $X$ can be thus even or odd, and the kernel of $\Omega$ consists of the constant functions, due to the conservation of the energy. At long wavelengths only the odd functions matter, and the heat current has a memory, encoded by
$$\kappa(s)=\left<(s+\Omega)^{-1}v,v\right>$$
with the diffusivity being $\alpha=\kappa(0)$. If $l$ is the depth where the heat enters, and $\varphi(\omega)$ is the delay of the temperature of the surface, at frequency $\omega=2\pi f$, our first result is as follows:

\begin{main}
At long wavelengths, for any crystal, we have:
\begin{enumerate}
\item If $l=0$ then $0<\varphi(\omega)<45^\circ$, at any frequency $\omega>0$.

\item If $l>0$ then $\varphi(\omega)$ goes to $45^\circ$ for $\omega\to0$, and to $90^\circ$ for $\omega\to\infty$. If $l$ is small enough, depending on the crystal, it takes in between values which are smaller than $45^\circ$.

\item Such values appear precisely when $l<l_*$, with $l_*>0$ depending on the crystal. We have $l_*\leq c\sqrt{\alpha\tau}$, with $\tau=-\kappa'(0)/\alpha$, and with $c=0.4624\ldots$ being given by $c^2=u(1-u^2)^2/(1+u^2)^2$, where $u^2=\sqrt{17}-4$. The equality holds precisely when $v$ is an eigenvector of $\Omega$.
\end{enumerate}
\end{main}

Thus the effect found in \cite{bea} is universal, which agrees with one of the conclusions there, but for this same reason it says nothing special about a given crystal. This brings us to the criterion of Hardy, which asks for the smallest nonzero eigenvalue of $\Omega$ to have only odd eigenvectors, the idea being that the heat current should decay slower than the rest. In relation with this, we have:

\begin{main}
The criterion of Hardy has the following properties:
\begin{enumerate}
\item For any crystal with at least $4$ modes there is another crystal having the same $\kappa$, and so the same delay at long wavelengths, at all frequencies and for all $l$, with opposite conclusion for the criterion.

\item The criterion holds for any crystal in the relaxation time approximation, when the smallest collision rate is attained by a single pair $\{x,\bar{x}\}$.

\item The criterion fails when the collisions are mostly elastic, provided that the elastic ones relax all the odd functions, and that there are at least $2$ energies.
\end{enumerate}
\end{main}

The collisions with the isotopes, which are important in natural germanium, are elastic, and we will see that, for symmetry reasons, they act on the velocity just by multiplication by a rate. The computations in \cite{hzh} are for pure germanium, where the criterion fails because of the other collisions. What we obtain is another mechanism which makes the criterion fail, when the isotopes dominate. This cannot be applied directly to natural germanium, because the rates of these collisions go to 0 for the long phonons. On the other hand the criterion does not guarantee the waves either, because we will see in a moment a model where it holds, with the heat current being the slowest function, and where there are no waves, in the sense explained there.

The above statements are about long wavelengths, while in germanium the phonons fly far, compared with the depth where the heat enters. The next result takes this into account, for a surface reflecting the phonons as a mirror:

\begin{main}
For any crystal, with a mirror surface, the delay is given at low frequencies by
$$\varphi(\omega)=45^\circ-(\xi-l)\sqrt{\frac{\omega}{2\alpha}}+O(\omega)$$
in radians for the last $2$ terms, with $\xi\geq0$ being an explicit length, depending on the collisions and on $l>0$. We have $\xi>0$, unless the function $v\cdot\Omega^{-1}v$ is constant, as for the telegraph equation, with $\Omega^{-1}$ being the inverse on the odd functions.
\end{main}

So, the relaxation time is not the main reason for the decrease of the delay. What comes first is the free flight of the phonons close to the surface, and $\xi$ is a mathematical analogue of the extrapolation length, in the theory of the diffusion of light and of neutrons \cite{czw}. In the case of a single rate and of a single speed we have $\xi\simeq(\Lambda/3)\ln(\Lambda/l)$ for $l$ small, with $\Lambda$ being the mean free path, and $\xi>l$ happens for $l<0.374\Lambda$.

A mirror is the simplest case, but not the most realistic one. For a surface reflecting the phonons in random directions, and again with one speed and one rate, we will compute the delay exactly, at all frequencies, by using the function $H$ of Chandrasekhar \cite{cha}. This is the situation studied numerically in \cite{hzh}. The above formula still holds, with $\xi>0$ being about 2 times smaller. For general crystals, and for surfaces which are in between, we will have a formula for $\xi$ in terms of matrices, showing that for $l\to0$ the length $\xi$ decreases with the roughness of the surface, without changing its sign. Surprisingly, for $l>0$ and a rough surface it can be negative.

Finally, we discuss the waves themselves. These can be seen by looking at a fixed wavelength, as in the experiments with thermal gratings, and mathematically they correspond to the modes $e^{iqz+st}$ with $s$ not real. We consider an isotropic gas in dimension $d$, and the model of Callaway \cite{cal}, with a single speed, with total rate $\gamma$, and with a part $\rho\in[0,1)$ of the collisions conserving the momentum. The free flight of the phonons gives a continuous spectrum, at $Re(s)=-\gamma$, and we are interested in the modes which decay slower. We will prove that the dimension plays a key role here:

\begin{main}
In the above model, there is a wavelength having modes with $s$ not real, and with $Re(s)>-\gamma$, precisely in the following cases:
\begin{enumerate}
\item In dimension $d=1$, always.

\item In dimension $d\geq2$, when $\rho>\rho_0(d)$, where with $m=\sqrt{\pi}\,\Gamma(d/2)/\Gamma((d-1)/2)$ we have:
$$\rho_0(d)=\frac{d-2}{d}\left(1+\frac{m}{\sqrt{m^2-d+2}}\right)^{-1}$$
\end{enumerate}
This number is $0$ for $d=2$, then $(\pi\sqrt{\pi^2-4}-\pi^2+4)/12=0.1451\ldots$ for $d=3$, and it goes to $0.3761\ldots$ for $d\to\infty$. The wavelengths having such modes form an interval.
\end{main}

We will prove as well that in the relaxation time approximation, with arbitrarily many speeds and rates, there are no such modes in any dimension $d\geq2$, with $Re(s)$ bigger than minus the smallest rate. Thus the telegraph equation, which is the case $d=1$, is misleading, because in dimensions 2 and 3, without conservation of the momentum, there are no waves of this type, although the delay drops below $45^\circ$, as explained above. So, the delay and the waves are indeed different things.

The equation behind Theorem D is old, and appears as well for neutrons, and for relativistic gases. Complex solutions of it were computed by Sj\"ostrand \cite{sjo}, and for other results see \cite{bgs}, \cite{gkd}, \cite{hoz}, \cite{psj}, \cite{rom}. What we prove here is the exact range of $\rho$, in any dimension. The fact that the threshold disappears in dimension 2 could be one of the reasons why second sound is easier to see in graphite \cite{dea}, \cite{hea}, which is a layered material, but this is only a guess, because a mode can exist without being easy to see.

In practice, one does not see the modes, but the amplitude $T(q,t)$ of a grating with wavelength $\lambda=2\pi/q$, as a function of time. This starts at $T(q,0)=1$, and its negative values, which are the usual sign of second sound, appear as well when the phonons fly freely, as explained in \cite{zhw}. We will compute the exact wavelengths where this happens:

\begin{main}
In the above model, in dimension $d\geq2$, and with $\Lambda$ being the mean free path, there is a critical wavelength $\lambda(\rho)$, such that:
\begin{enumerate}
\item If $\lambda\geq\lambda(\rho)$ we have $T(q,t)\geq e^{-\gamma t}$ for any $t\geq0$.

\item If $\lambda<\lambda(\rho)$ then $T(q,t)$ changes its sign infinitely many times.
\end{enumerate}
The function $\lambda(\rho)$ is continuous and strictly increasing, and goes to $\infty$ for $\rho\to1$. For $\rho\leq\rho_0(d)$ we have $\lambda(\rho)=4\pi\Lambda/(m+\sqrt{m^2-4d\rho})$, and in particular $\lambda(0)$ is $2\pi\Lambda$ in dimension $2$, and $4\Lambda$ in dimension $3$.
\end{main}

So, the sign of the amplitude and the waves are different things too. In dimension 3, and for $\rho\leq\rho_0(3)$, the changes of sign come from the free flight, and there are no waves. But if the amplitude of a grating with $\lambda\geq4\Lambda$ becomes negative then some of the collisions conserve the momentum, and if $\Lambda$ is known then the critical wavelength determines $\rho$. This is the type of test which was asked for in \cite{hzh}. The assumption that there is only one speed is important here, and we will give a counterexample with 2 speeds.

We will apply all this to germanium, by computing its phonons. The squared speeds of the waves fitted in \cite{bea} are, between 15 K and 300 K, only about 6\% to 8\% of the bound that we obtain. If the constants of the fits are those describing the low frequencies, which is an assumption, then the extreme relaxation times must differ by a factor of about 46 or more. We will also compute the delay, by using the phonons of germanium. At 50 K and 100 MHz, and with rates proportional to the square of the frequency, we obtain about $33^\circ$, for a mirror surface, while the telegraph equation with the constants in \cite{bea} gives $13^\circ$, and this does not change when taking into account the size of the heated spot. This is a comparison between 2 models, and a comparison with the measurements would require the data, and a model for the optical detection.

The paper is organized as follows: in section 1 we discuss the phonons and their collisions, in sections 2--3 we study the response at long wavelengths, in sections 4--5 we discuss the criterion of Hardy and the isotopes, in sections 6--7 we study the heated surface, in sections 8--10 we discuss the waves, and in sections 11--12 we do the computations for germanium, and we end with some questions.

\bigskip

{\em Acknowledgements.} We thank GPT 6.3 for 2 careful reports on this paper, which corrected several mistakes, and which contributed a lot to its content. The general bound in Theorem A, the matrix formula for the length $\xi$, its positivity for a gas with a rough surface, the formula of the threshold for the damping of the waves, and the proofs of Theorem D and Theorem E in arbitrary dimension, and for any time, are due to him, as well as the counterexample with 2 speeds.

\section{Phonons and their collisions}

Germanium has 2 atoms per cell, so there are 6 phonon modes for each wave vector, 3 acoustic and 3 optical. We discretize the wave vectors, and we obtain a finite set $X$ of modes. A mode $x$ has a frequency $\omega_x$, and a velocity, and if the temperature is $\Theta$ it contributes to the heat capacity. We will only look at what happens in one direction, orthogonal to the surface, or parallel to the wave vector of a grating, and we denote by $v(x)$ the velocity in this direction. The reversal of the wave vector is an involution $x\to\bar{x}$, which preserves the frequency and changes the sign of the velocity. When the direction is orthogonal to a mirror of the crystal, as for the faces 100 of germanium, we can use this mirror too, for defining $\bar{x}$.

When the crystal is slightly out of equilibrium, we describe the population of the mode $x$ by its temperature $\Theta+u(x)$, with $u(x)$ small. By linearizing the equation of Boltzmann, we are led to the following notion:

\begin{definition}
A crystal is a finite set $X$, with weights $c_x>0$ having sum $1$, with an involution $x\to\bar{x}$ without fixed points preserving the weights, with a nonzero function $v:X\to\mathbb R$ satisfying $v(\bar{x})=-v(x)$, and with a real matrix $\Omega$, self-adjoint and positive on the space $l^2(X)$, with scalar product
$$\left<f,g\right>=\sum_xc_xf(x)\overline{g(x)}$$
which commutes with the involution, and whose kernel consists of the constant functions.
\end{definition}

Here $c_x$ is the part of the mode $x$ in the heat capacity. The equation is then, for a source of heat $S(z,t)$ which distributes the energy as in equilibrium, and which is divided by the heat capacity:
$$\frac{\partial u}{\partial t}+v\frac{\partial u}{\partial z}+\Omega u=S\cdot1$$
The temperature is $T=\left<u,1\right>$, and the heat current, divided by the heat capacity, is $J=\left<vu,1\right>$. Since $\Omega$ is symmetric and $\Omega1=0$, by taking the scalar product with $1$ we obtain the conservation of the energy:
$$\frac{\partial T}{\partial t}+\frac{\partial J}{\partial z}=S$$

\begin{center}
\begin{tikzpicture}[scale=1]
\fill[brown!12] (0,-1.6) rectangle (9,1.6);
\draw[thick] (0,-1.6)--(0,1.6);
\foreach \y in {-.9,-.3,.3,.9} \draw[magenta,thick,->] (-2.2,\y)--(-.1,\y);
\foreach \i in {0,...,17} \fill[magenta,opacity={.5*exp(-.25*\i)}] ({.07*\i},-1.25) rectangle ({.07*\i+.07},1.25);
\draw[<->] (0,-1.42)--(.55,-1.42) node[right]{\small $l$};
\draw[blue,thick] (.4,.5)--(3.1,1.2)--(4.2,.1)--(6.9,.7)--(7.6,-.5);
\draw[blue,thick,->] (7.6,-.5)--(6.2,-1.1);
\draw[blue,thick] (.5,-.3)--(0,-.6)--(1.9,-.95);
\draw[blue,thick,->] (1.9,-.95)--(4.6,-.75);
\foreach \p in {(3.1,1.2),(4.2,.1),(6.9,.7),(7.6,-.5),(1.9,-.95)} \fill[blue] \p circle(.06);
\node[magenta] at (-1.2,1.3){\small light};
\node[blue] at (5.5,.68){\small $\Lambda$};
\draw[->] (8,-1.3)--(8.8,-1.3) node[above]{\small $z$};
\end{tikzpicture}

\smallskip

{\footnotesize A surface heated at depth $l$, with phonons flying over distances of order $\Lambda$ between collisions.}
\end{center}

There are 3 main types of collisions. The normal collisions, and the umklapp ones, involve 3 phonons, and change their energies, with the first ones conserving the total momentum, and the second ones not. The third type are the elastic collisions, with the isotopes, and with the defects. In practice the matrix $\Omega$ is often simplified as follows:

\begin{definition}
A crystal is in the relaxation time approximation when its collision matrix is
$$\Omega f=\Gamma f-\frac{\left<f,\Gamma\right>}{\left<1,\Gamma\right>}\,\Gamma$$
with $\Gamma:X\to(0,\infty)$ being a function satisfying $\Gamma(\bar{x})=\Gamma(x)$, called collision rate.
\end{definition}

In other words, a phonon disappears with rate $\Gamma(x)$, and the energy is given back to all the modes, with the same profile for all the phonons, which must be then $\Gamma$, in order for $\Omega$ to be symmetric and to conserve the energy. The fact that $\Omega$ is positive, with the constants as kernel, comes from the Cauchy-Schwarz inequality $|\left<f,\Gamma\right>|^2\leq\left<\Gamma f,f\right>\left<\Gamma,1\right>$. Since $v$ is odd we have $\left<v,\Gamma\right>=0$, and so $\Omega v=\Gamma v$.

The simplest example is $X=\{\pm\}$, with $v=\pm v_0$ and $\Gamma=1/\tau$. Here $u=T+J/v$, and the equation reads $\tau\partial_tJ+J=-v_0^2\tau\,\partial_zT$, so together with the conservation of the energy we obtain the telegraph equation, with $\alpha=v_0^2\tau$, and with $(1+\tau\partial_t)S$ on the right, when there is a source. So, the telegraph equation is exact for a crystal of dimension 1 with a single speed, and approximate in general.

We can now compute the response of an arbitrary crystal. We consider a source $e^{iqz+st}$ with $q$ real and $Re(s)>0$. The solution is $u=(s+\Omega+iqv)^{-1}1\cdot e^{iqz+st}$, so the temperature is $\chi(q,s)e^{iqz+st}$ with
$$\chi(q,s)=\left<(s+\Omega+iqv)^{-1}1,1\right>$$
and we have here the following result, which is well known in various forms, see \cite{vsh}, \cite{zdo}:

\begin{theorem}
The temperature response of a crystal is given by
$$\chi(q,s)=\frac{1}{s+q^2\kappa(q,s)}\quad,\quad\kappa(q,s)=\left<(s+\Omega_-+q^2v(s+\Omega_+)^{-1}v)^{-1}v,v\right>$$
where $\Omega_-$ is the restriction of $\Omega$ to the odd functions, and $\Omega_+$ is its restriction to the even functions which are orthogonal to $1$, the products with $v$ being projected on this latter space.
\end{theorem}

\begin{proof}
We write the solution of $(s+\Omega+iqv)u=1$ as $u=\chi+f+g$, with $f$ being even and orthogonal to $1$, and with $g$ being odd. By separating the 3 components, we obtain:
$$s\chi+iq\left<g,v\right>=1\quad,\quad(s+\Omega_+)f+iqP(vg)=0\quad,\quad(s+\Omega_-)g+iqv(\chi+f)=0$$
Here $P$ is the projection on the even functions orthogonal to $1$. The second equation gives $f=-iq(s+\Omega_+)^{-1}P(vg)$, and by plugging this into the third one we obtain:
$$(s+\Omega_-+q^2v(s+\Omega_+)^{-1}Pv)g=-iq\chi v$$
Thus we have $\left<g,v\right>=-iq\chi\kappa(q,s)$, and the first equation gives the result.
\end{proof}

\section{The response at long wavelengths}

When the wavelength is much bigger than the distances traveled by the phonons between collisions, we can set $q=0$ in the function $\kappa(q,s)$. We call this the approximation of long wavelengths. This is a model, rather than a limit, because we will use it with sources containing all the wavelengths, and in section 6 we will see what is lost. What remains is the function $\kappa(s)=\kappa(0,s)$, given by
$$\kappa(s)=\left<(s+\Omega)^{-1}v,v\right>$$
and the equation of the heat becomes, for the Laplace transforms, $sT-\kappa(s)\partial^2T/\partial z^2=S$. In terms of time, this means that the heat current depends on the past values of the gradient of the temperature, according to the kernel $\left<e^{-t\Omega}v,v\right>$.

The eigenvectors of $\Omega$ can be chosen odd or even, and are called relaxons in \cite{cma}, \cite{smc}. By diagonalizing the matrix $\Omega$ we obtain the following description, which is the starting point for everything that follows:

\begin{proposition}
We have a formula of the following type, with $\mu$ being a positive measure on $(0,\infty)$, whose atoms are at the eigenvalues of $\Omega$ having odd eigenvectors:
$$\kappa(s)=\int\frac{d\mu(\lambda)}{\lambda+s}$$
The total mass of $\mu$ is $\left<v,v\right>$, the diffusivity is $\alpha=\int\lambda^{-1}d\mu(\lambda)$, and any finitely supported positive measure $\mu\neq0$ on $(0,\infty)$ appears in this way, from a crystal.
\end{proposition}

\begin{proof}
Let $e_i$ be an orthonormal basis of the odd functions, formed by eigenvectors, $\Omega e_i=\lambda_ie_i$. Then $\mu=\sum_i|\left<v,e_i\right>|^2\delta_{\lambda_i}$, and the first 2 assertions are clear, the eigenvalues being nonzero, because the constants are even. Conversely, let $\mu=\sum_{i=1}^nm_i\delta_{\lambda_i}$, and take $X=\{\pm1,\ldots,\pm n\}$, with equal weights. The odd functions form a space of dimension $n$, and we choose there any nonzero $v$ with $\left<v,v\right>=\sum_im_i$. We can find an orthonormal basis $e_i$ of this space with $v=\sum_i\sqrt{m_i}e_i$, and then we set $\Omega e_i=\lambda_ie_i$, and we take $\Omega$ to be an arbitrary positive matrix on the even functions, with the constants as kernel.
\end{proof}

The mass $\left<v,v\right>$ depends only on the frequencies of the phonons and on the temperature, and not on the collisions. This is a sum rule, known since a long time, see \cite{ejo}, \cite{zdo}. In an isotropic situation it is $1/3$ of the average of the squared velocity of the phonons.

Let us see now what happens when heating the surface. We assume that the heat enters with an exponential profile, $S=e^{-z/l}/l$, and that no heat flows across the surface $z=0$. We have:

\begin{proposition}
At long wavelengths, the temperature of the surface at $z=0$, for a source $S=e^{st}e^{-z/l}/l$ on the half-space $z>0$, is $T_0(s)e^{st}$ with
$$\frac{1}{T_0(s)}=\sqrt{s\kappa(s)}+ls$$
where the square root is the one having positive real part.
\end{proposition}

\begin{proof}
We extend everything to $z<0$ by symmetry, so that the condition at the surface is satisfied. The Fourier transform of $S(|z|)$ is $2/(1+q^2l^2)$, and we obtain, with $k^2=s/\kappa(s)$ and $Re(k)>0$:
$$T_0(s)=\frac{1}{\pi}\int_{-\infty}^\infty\frac{dq}{(1+q^2l^2)(s+q^2\kappa(s))}=\frac{1}{\kappa k(1+lk)}$$
We have $\kappa k=\sqrt{s\kappa}$ and $\kappa k^2=s$, which gives the formula in the statement.
\end{proof}

With $s=i\omega$ the temperature of the surface is the real part of $T_0(i\omega)e^{i\omega t}$, for a heating of type $\cos\omega t$. So, the delay, as an angle, is the following number:
$$\varphi(\omega)=-\arg T_0(i\omega)=\arg\left(\sqrt{i\omega\kappa(i\omega)}+il\omega\right)$$
For the equation of Fourier we have $\kappa=\alpha$, and with $l=0$ we obtain $\varphi=45^\circ$, at any frequency. This is the classical result. Observe also that $\varphi$ does not change when multiplying $T_0$ by a positive constant, which is why it is easier to measure than the temperature itself.

We will need as well the behavior of the delay at low frequencies. If we set $\alpha=\int\lambda^{-1}d\mu(\lambda)$ and $\tau=\alpha^{-1}\int\lambda^{-2}d\mu(\lambda)$, we have the following formula:

\begin{theorem}
At long wavelengths, the delay at low frequencies is given by
$$\varphi(\omega)=\frac{\pi}{4}+l\sqrt{\frac{\omega}{2\alpha}}-\frac{\omega}{2}\left(\tau+\frac{l^2}{\alpha}\right)+O(\omega^{3/2})$$
and if we replace the crystal by the telegraph equation having the same $\alpha,\tau$, the result is the same, up to $O(\omega^{3/2})$.
\end{theorem}

\begin{proof}
We have $\kappa(s)=\alpha(1-\tau s+O(s^2))$, so $\sqrt{s\kappa(s)}=\sqrt{\alpha s}(1-\tau s/2+O(s^2))$, and we get:
$$\frac{1}{T_0(s)}=\sqrt{\alpha s}\left(1+l\sqrt{\frac{s}{\alpha}}-\frac{\tau s}{2}+O(s^2)\right)$$
The logarithm of the quantity between parentheses is $l\sqrt{s/\alpha}-\tau s/2-l^2s/(2\alpha)+O(s^{3/2})$. For $s=i\omega$ the imaginary part of $\sqrt{s}$ is $\sqrt{\omega/2}$, and this gives the formula. Since only $\alpha,\tau$ appear, the last assertion is clear.
\end{proof}

\section{Dropping below 45 degrees}

We know from the above that the delay starts at $45^\circ$, and that it first increases when $l>0$. We will see now that it must decrease afterwards, if $l$ is small. We first have:

\begin{theorem}
At long wavelengths, for any crystal and any $\omega>0$, we have
$$0<\varphi(\omega)<\frac{\pi}{4}$$
when $l=0$. When $l>0$ we have $\varphi(\omega)\to\pi/4$ for $\omega\to0$ and $\varphi(\omega)\to\pi/2$ for $\omega\to\infty$, and for $l$ small enough, depending on the crystal, $\varphi$ takes values smaller than $\pi/4$.
\end{theorem}

\begin{proof}
Each number $1/(\lambda+i\omega)$ has its argument in $(-\pi/2,0)$, so the same holds for $\kappa(i\omega)$, which is a positive combination of such numbers. Thus $i\omega\kappa(i\omega)$ has its argument in $(0,\pi/2)$, and its square root in $(0,\pi/4)$, which proves the first assertion. When $l>0$ the limit at $\omega\to0$ comes from Theorem 2.3. For $\omega\to\infty$ we have $s\kappa(s)\to\left<v,v\right>$, which is finite, and so the term $il\omega$ dominates, and $\varphi\to\pi/2$. Finally, let us fix a frequency $\omega$. When $l\to0$ the delay at this frequency goes to the one for $l=0$, which is smaller than $\pi/4$, and this gives the last assertion.
\end{proof}

Thus, for $l>0$ small, the delay increases, then drops below $45^\circ$, and then goes to $90^\circ$, for any crystal. This is the type of curve found in \cite{bea}, and described there by using the telegraph equation. The program {\tt crystals.py} tests this theorem, and those in sections 1, 6 and 7, on random crystals. In the kinetic theory, the fact that the delay can be smaller than $45^\circ$ goes back to \cite{yda}, where the temperature of the phonons entering the crystal is prescribed.

When there is only one relaxation rate, the condition on $l$ can be made explicit. We say that a crystal has one relaxation rate $1/\tau$ when $\Omega v=v/\tau$, and then $\kappa(s)=\alpha/(1+\tau s)$, as for the telegraph equation.

\begin{theorem}
Assume that the crystal has one relaxation rate $1/\tau$. Then at long wavelengths we have $\varphi(\omega)<\pi/4$ precisely when, with $\theta=\arctan(\omega\tau)$,
$$\frac{l^2}{\alpha\tau}<\tan\frac{\theta}{2}\cdot\cos^2\theta$$
and there are frequencies with this property if and only if $l<c\sqrt{\alpha\tau}$, with the number $c=0.4624\ldots$ given by $c^2=u(1-u^2)^2/(1+u^2)^2$, with $u^2=\sqrt{17}-4$.
\end{theorem}

\begin{proof}
With $s=i\omega$ we have $s\kappa(s)=\alpha\cdot i\omega/(1+i\omega\tau)$, whose argument is $\pi/2-\theta$. Also $k=\sqrt{s/\kappa}$ has argument $\pi/4+\theta/2$, and modulus $r/l$, where:
$$r^2=\frac{l^2}{\alpha\tau}\cdot\omega\tau\sqrt{1+\omega^2\tau^2}=\frac{l^2}{\alpha\tau}\cdot\frac{\sin\theta}{\cos^2\theta}$$
We have $\varphi=\pi/4-\theta/2+\arg(1+lk)$, so the condition is $\arg(1+re^{i(\pi/4+\theta/2)})<\theta/2$. This means that the number $(1+re^{i(\pi/4+\theta/2)})e^{-i\theta/2}$ has negative imaginary part, and this imaginary part is $r\sin(\pi/4)-\sin(\theta/2)$. Thus the condition is $r^2<2\sin^2(\theta/2)$, and we obtain
$$\frac{l^2}{\alpha\tau}<\frac{2\sin^2(\theta/2)\cos^2\theta}{\sin\theta}=\tan\frac{\theta}{2}\cdot\cos^2\theta$$
as claimed. With $u=\tan(\theta/2)\in(0,1)$ the function on the right is $u(1-u^2)^2/(1+u^2)^2$. Its logarithmic derivative vanishes when $1-u^4=8u^2$, which gives $u^2=\sqrt{17}-4$, and this is the maximum, because the function vanishes at $u=0$ and at $u=1$.
\end{proof}

For a general crystal there is a similar result, showing that the above constant is the best one. We recall that $\alpha=\int\lambda^{-1}d\mu(\lambda)$ and $\alpha\tau=\int\lambda^{-2}d\mu(\lambda)$:

\begin{theorem}
At long wavelengths, for any crystal, we have $\varphi(\omega)<\pi/4$ precisely when
$$l^2<F(\omega)\quad,\quad F(\omega)=\frac{|\kappa(i\omega)|-Re\,\kappa(i\omega)}{\omega}$$
and so there are such frequencies precisely when $l<l_*$, with $l_*^2=\max F$. We have $l_*\leq c\sqrt{\alpha\tau}$, with $c$ as above, with equality precisely when there is one relaxation rate.
\end{theorem}

\begin{proof}
Let $z=\sqrt{i\omega\kappa(i\omega)}$, whose argument is in $(0,\pi/4)$. We have $\varphi(\omega)=\arg(z+il\omega)$, so the condition is $l\omega<Re(z)-Im(z)$. The square of this latter number is $|z|^2-Im(z^2)=\omega(|\kappa(i\omega)|-Re\,\kappa(i\omega))$, which gives the first assertion. The function $F$ is positive, and goes to $0$ for $\omega\to0$ and for $\omega\to\infty$, so it has a maximum. By the triangle inequality, and by Theorem 3.2 for each of the rates $\lambda$, with $\alpha\tau=1/\lambda^2$ up to the normalization, we have
$$F(\omega)\leq\int\frac{1}{\omega}\left(\frac{1}{|\lambda+i\omega|}-\frac{\lambda}{|\lambda+i\omega|^2}\right)d\mu(\lambda)\leq c^2\int\frac{d\mu(\lambda)}{\lambda^2}=c^2\alpha\tau$$
and since the numbers $1/(\lambda+i\omega)$ have different arguments, for different values of $\lambda$, the first inequality is strict when there are several rates.
\end{proof}

Here are the delays for one relaxation rate, and for several values of $l$, computed by the program {\tt pictures.py}, as functions of the frequency:

\begin{center}
\begin{tikzpicture}[xscale=1.9,yscale=.75]
\draw[->] (-3,0)--(2.2,0) node[right]{\small $\omega\tau$};
\draw[->] (-3,0)--(-3,6.4) node[above]{\small $\varphi$};
\foreach \x/\t in {-2/0.01,-1/0.1,0/1,1/10,2/100} \draw (\x,.08)--(\x,-.08) node[below]{\small \t};
\foreach \y/\t in {0/0,1/15,2/30,3/45,4/60,5/75,6/90} \draw (-2.96,\y)--(-3.04,\y) node[left]{\small $\t^\circ$};
\draw[dashed] (-3,3)--(2,3);
\draw[brown,thick] plot coordinates {(-3.000,3.082)(-2.950,3.086)(-2.900,3.091)(-2.850,3.096)(-2.800,3.102)(-2.750,3.107)(-2.700,3.113)(-2.650,3.119)(-2.600,3.126)(-2.550,3.133)(-2.500,3.140)(-2.450,3.148)(-2.400,3.156)(-2.350,3.164)(-2.300,3.173)(-2.250,3.182)(-2.200,3.192)(-2.150,3.202)(-2.100,3.212)(-2.050,3.223)(-2.000,3.234)(-1.950,3.246)(-1.900,3.258)(-1.850,3.271)(-1.800,3.284)(-1.750,3.298)(-1.700,3.312)(-1.650,3.326)(-1.600,3.341)(-1.550,3.356)(-1.500,3.372)(-1.450,3.388)(-1.400,3.404)(-1.350,3.421)(-1.300,3.438)(-1.250,3.455)(-1.200,3.472)(-1.150,3.489)(-1.100,3.507)(-1.050,3.524)(-1.000,3.541)(-0.950,3.558)(-0.900,3.574)(-0.850,3.590)(-0.800,3.606)(-0.750,3.621)(-0.700,3.635)(-0.650,3.649)(-0.600,3.663)(-0.550,3.676)(-0.500,3.690)(-0.450,3.703)(-0.400,3.717)(-0.350,3.733)(-0.300,3.751)(-0.250,3.772)(-0.200,3.798)(-0.150,3.829)(-0.100,3.868)(-0.050,3.914)(0.000,3.970)(0.050,4.036)(0.100,4.112)(0.150,4.197)(0.200,4.290)(0.250,4.390)(0.300,4.495)(0.350,4.602)(0.400,4.709)(0.450,4.815)(0.500,4.917)(0.550,5.014)(0.600,5.107)(0.650,5.193)(0.700,5.272)(0.750,5.345)(0.800,5.412)(0.850,5.473)(0.900,5.528)(0.950,5.578)(1.000,5.623)(1.050,5.663)(1.100,5.699)(1.150,5.731)(1.200,5.760)(1.250,5.786)(1.300,5.809)(1.350,5.830)(1.400,5.848)(1.450,5.865)(1.500,5.879)(1.550,5.892)(1.600,5.904)(1.650,5.915)(1.700,5.924)(1.750,5.932)(1.800,5.939)(1.850,5.946)(1.900,5.952)(1.950,5.957)(2.000,5.962)};
\draw[blue,thick] plot coordinates {(-3.000,3.037)(-2.950,3.039)(-2.900,3.041)(-2.850,3.044)(-2.800,3.046)(-2.750,3.049)(-2.700,3.051)(-2.650,3.054)(-2.600,3.057)(-2.550,3.060)(-2.500,3.063)(-2.450,3.066)(-2.400,3.070)(-2.350,3.073)(-2.300,3.077)(-2.250,3.081)(-2.200,3.085)(-2.150,3.089)(-2.100,3.093)(-2.050,3.098)(-2.000,3.102)(-1.950,3.107)(-1.900,3.112)(-1.850,3.117)(-1.800,3.122)(-1.750,3.127)(-1.700,3.132)(-1.650,3.137)(-1.600,3.143)(-1.550,3.148)(-1.500,3.153)(-1.450,3.158)(-1.400,3.163)(-1.350,3.167)(-1.300,3.172)(-1.250,3.176)(-1.200,3.179)(-1.150,3.182)(-1.100,3.184)(-1.050,3.186)(-1.000,3.186)(-0.950,3.186)(-0.900,3.185)(-0.850,3.182)(-0.800,3.178)(-0.750,3.172)(-0.700,3.164)(-0.650,3.155)(-0.600,3.144)(-0.550,3.131)(-0.500,3.116)(-0.450,3.100)(-0.400,3.082)(-0.350,3.064)(-0.300,3.046)(-0.250,3.029)(-0.200,3.015)(-0.150,3.004)(-0.100,3.000)(-0.050,3.004)(0.000,3.018)(0.050,3.045)(0.100,3.085)(0.150,3.142)(0.200,3.214)(0.250,3.303)(0.300,3.407)(0.350,3.525)(0.400,3.655)(0.450,3.794)(0.500,3.939)(0.550,4.087)(0.600,4.235)(0.650,4.380)(0.700,4.520)(0.750,4.654)(0.800,4.780)(0.850,4.898)(0.900,5.007)(0.950,5.107)(1.000,5.198)(1.050,5.281)(1.100,5.356)(1.150,5.424)(1.200,5.485)(1.250,5.540)(1.300,5.589)(1.350,5.633)(1.400,5.673)(1.450,5.708)(1.500,5.740)(1.550,5.768)(1.600,5.793)(1.650,5.815)(1.700,5.835)(1.750,5.853)(1.800,5.869)(1.850,5.883)(1.900,5.896)(1.950,5.907)(2.000,5.917)};
\draw[magenta,very thick] plot coordinates {(-3.000,3.008)(-2.950,3.009)(-2.900,3.009)(-2.850,3.009)(-2.800,3.010)(-2.750,3.010)(-2.700,3.011)(-2.650,3.011)(-2.600,3.011)(-2.550,3.012)(-2.500,3.012)(-2.450,3.012)(-2.400,3.013)(-2.350,3.013)(-2.300,3.013)(-2.250,3.013)(-2.200,3.014)(-2.150,3.014)(-2.100,3.014)(-2.050,3.013)(-2.000,3.013)(-1.950,3.013)(-1.900,3.012)(-1.850,3.011)(-1.800,3.010)(-1.750,3.009)(-1.700,3.008)(-1.650,3.006)(-1.600,3.003)(-1.550,3.001)(-1.500,2.997)(-1.450,2.993)(-1.400,2.989)(-1.350,2.984)(-1.300,2.977)(-1.250,2.970)(-1.200,2.962)(-1.150,2.952)(-1.100,2.942)(-1.050,2.929)(-1.000,2.915)(-0.950,2.898)(-0.900,2.880)(-0.850,2.859)(-0.800,2.835)(-0.750,2.808)(-0.700,2.778)(-0.650,2.745)(-0.600,2.707)(-0.550,2.665)(-0.500,2.619)(-0.450,2.569)(-0.400,2.514)(-0.350,2.455)(-0.300,2.391)(-0.250,2.324)(-0.200,2.254)(-0.150,2.183)(-0.100,2.112)(-0.050,2.042)(0.000,1.975)(0.050,1.914)(0.100,1.861)(0.150,1.817)(0.200,1.784)(0.250,1.765)(0.300,1.761)(0.350,1.773)(0.400,1.802)(0.450,1.849)(0.500,1.914)(0.550,1.997)(0.600,2.099)(0.650,2.219)(0.700,2.356)(0.750,2.509)(0.800,2.675)(0.850,2.854)(0.900,3.041)(0.950,3.234)(1.000,3.429)(1.050,3.624)(1.100,3.816)(1.150,4.001)(1.200,4.179)(1.250,4.347)(1.300,4.504)(1.350,4.650)(1.400,4.785)(1.450,4.908)(1.500,5.020)(1.550,5.122)(1.600,5.214)(1.650,5.297)(1.700,5.372)(1.750,5.439)(1.800,5.499)(1.850,5.553)(1.900,5.601)(1.950,5.644)(2.000,5.683)};
\draw[magenta,thick,densely dotted] plot coordinates {(-3.000,2.998)(-2.950,2.998)(-2.900,2.998)(-2.850,2.997)(-2.800,2.997)(-2.750,2.997)(-2.700,2.996)(-2.650,2.996)(-2.600,2.995)(-2.550,2.995)(-2.500,2.994)(-2.450,2.993)(-2.400,2.992)(-2.350,2.991)(-2.300,2.990)(-2.250,2.989)(-2.200,2.988)(-2.150,2.986)(-2.100,2.985)(-2.050,2.983)(-2.000,2.981)(-1.950,2.979)(-1.900,2.976)(-1.850,2.973)(-1.800,2.970)(-1.750,2.966)(-1.700,2.962)(-1.650,2.957)(-1.600,2.952)(-1.550,2.946)(-1.500,2.940)(-1.450,2.932)(-1.400,2.924)(-1.350,2.915)(-1.300,2.904)(-1.250,2.893)(-1.200,2.880)(-1.150,2.865)(-1.100,2.849)(-1.050,2.830)(-1.000,2.810)(-0.950,2.787)(-0.900,2.761)(-0.850,2.732)(-0.800,2.700)(-0.750,2.664)(-0.700,2.624)(-0.650,2.579)(-0.600,2.530)(-0.550,2.475)(-0.500,2.415)(-0.450,2.349)(-0.400,2.276)(-0.350,2.198)(-0.300,2.113)(-0.250,2.022)(-0.200,1.925)(-0.150,1.823)(-0.100,1.718)(-0.050,1.610)(0.000,1.500)(0.050,1.390)(0.100,1.282)(0.150,1.177)(0.200,1.075)(0.250,0.978)(0.300,0.887)(0.350,0.802)(0.400,0.724)(0.450,0.651)(0.500,0.585)(0.550,0.525)(0.600,0.470)(0.650,0.421)(0.700,0.376)(0.750,0.336)(0.800,0.300)(0.850,0.268)(0.900,0.239)(0.950,0.213)(1.000,0.190)(1.050,0.170)(1.100,0.151)(1.150,0.135)(1.200,0.120)(1.250,0.107)(1.300,0.096)(1.350,0.085)(1.400,0.076)(1.450,0.068)(1.500,0.060)(1.550,0.054)(1.600,0.048)(1.650,0.043)(1.700,0.038)(1.750,0.034)(1.800,0.030)(1.850,0.027)(1.900,0.024)(1.950,0.021)(2.000,0.019)};
\node[brown] at (-.95,4.25){\small 1};
\node[blue] at (0,2.66){\small 0.4625};
\node[magenta] at (.95,2.0){\small 0.12};
\node[magenta] at (1.55,.42){\small 0};
\end{tikzpicture}

\smallskip

{\footnotesize Delay for one relaxation rate, at long wavelengths, for 4 values of $l/\sqrt{\alpha\tau}$.}
\end{center}

With the constants used in \cite{bea} at room temperature, namely $\alpha=3.17\cdot10^{-5}$ m$^2$/s and $\tau=0.5$ ns, and with $l=14.7$ nm, we have $l/\sqrt{\alpha\tau}=0.117$. So, we are well below the threshold, and at lower temperatures even more, this quotient being at most 0.023, from 100 K down.

In practice, one does not heat the whole surface, but only a spot. We assume here that the conductivity $\kappa(s)$ is the same in all the directions, and that the temperature is averaged with a beam having the same center and the same shape as the one which heats. By using the Fourier transform along the surface, what we get instead of the formula in Proposition 2.2 is
$$T_0(s)=\int_0^\infty\frac{w(k)\,dk}{\kappa p(1+lp)}\quad,\quad p=\sqrt{k^2+\frac{s}{\kappa}}$$
with $w\geq0$ being a function depending on the shape, coming from the square of its Fourier transform. For instance, when both beams are Gaussian, of radius $R$, meaning that the intensity at $R$ is $e^{-2}$ times the one at the center, we have $w(k)=ke^{-k^2R^2/4}$, up to a constant. We have then:

\begin{theorem}
At long wavelengths, for any crystal as above, at any frequency and for any $l\geq0$, the delay for a heated spot is smaller than the delay for the whole surface. For Gaussian beams this delay increases with the radius $R$.
\end{theorem}

\begin{proof}
Let $-a$ be the argument of $\kappa(i\omega)$, with $0\leq a<\pi/2$, and let $H(k)=1/(\kappa p(1+lp))$. We have $p^2=k^2+i\omega/\kappa$, with $p$ in the first quadrant. When $k$ increases, $Im(p^2)$ is constant and $Re(p^2)$ increases, so $Re(p)$ increases and $Im(p)$ decreases. Thus the arguments of $p$ and of $1+lp$ decrease to 0, and the delay $-\arg H(k)$ decreases, from the one for the whole surface at $k=0$, to $-a$ at $k\to\infty$. These numbers are in an interval of length smaller than $\pi$, so $T_0(i\omega)$, which is an average of the numbers $H(k)$, has its delay strictly inside this interval.

For Gaussian beams, by differentiating with respect to $u=R^2/4$ we obtain
$$\frac{d(-\arg T_0)}{du}=\frac{1}{2|T_0|^2}\int_0^\infty\int_0^\infty(k^2-j^2)\,Im\left(H(k)\overline{H(j)}\right)w(k)w(j)\,dk\,dj$$
which is positive, because for $k>j$ the argument of $H(k)$ is bigger than that of $H(j)$.
\end{proof}

When the spot is small the delay can be much smaller, and goes to 0 at low frequencies for the equation of Fourier, because the heat escapes in all the directions. We will compute such delays for germanium, at the end of the paper.

\section{What the delay cannot see}

We discuss now the inverse problem, of recovering the collisions from the delay. At long wavelengths, and when the delay is known at all frequencies, we have the following answer:

\begin{theorem}
At long wavelengths, when $l>0$ is known, the delay $\varphi(\omega)$ at all frequencies determines the function $\kappa(s)$, and so the measure $\mu$, and the numbers $\alpha$ and $\left<v,v\right>$. When $l=0$ it determines $\kappa(s)$ and $\mu$ up to multiplication by a positive constant.
\end{theorem}

\begin{proof}
Let us set $G(s)=\sqrt{s\kappa(s)}+ls$. For $Re(s)>0$ the numbers $s/(\lambda+s)$ have positive real part, and so $s\kappa(s)$ too. Thus $G$ is analytic, without zeros, and with $|\arg G|<\pi/2$, on the half-plane $Re(s)>0$. It extends continuously to $i\mathbb R-\{0\}$, where its argument is $\varphi(\omega)$ at $s=i\omega$, and $-\varphi(\omega)$ at $s=-i\omega$. If 2 crystals have the same delay, $\arg G_1-\arg G_2$ is a bounded harmonic function on the half-plane, which vanishes on the boundary, except perhaps at $0$. Thus it vanishes everywhere, and so $G_1=cG_2$ with $c>0$ constant. When $l=0$ this gives $\kappa_1=c^2\kappa_2$. When $l>0$ we have $G_i(s)/s\to l$ for $s\to\infty$, so $c=1$, and $\kappa_1=\kappa_2$. Finally, $\mu$ is given by the poles and the residues of $\kappa$.
\end{proof}

It is quite remarkable that the depth $l$, which looks like an experimental complication, helps in fact for recovering everything. In practice, of course, the frequencies are limited, and this makes things unstable \cite{zdo}.

So, the delay knows everything about the odd functions which are seen by the velocity. But it knows nothing about the even ones, and here comes the criterion of Hardy \cite{har}:

\begin{definition}
A crystal satisfies the criterion of Hardy when the eigenvectors of $\Omega$ for its smallest nonzero eigenvalue are odd.
\end{definition}

When the smallest eigenvalue has both odd and even eigenvectors, the criterion is not satisfied. The idea is that, if an odd function decays slower than all the even ones, apart from the constants, there should be a regime where the heat current is almost conserved, and together with the conservation of the energy this gives waves. This is called driftless second sound, as opposed to the drifting one, coming from the conservation of the momentum. Note however that this odd function can be orthogonal to $v$, so that the heat current does not see it. In \cite{hzh} the eigenvalues were computed for pure germanium at 50 K and 300 K, and the criterion was found to fail. We have here:

\begin{theorem}
The criterion of Hardy has the following properties:
\begin{enumerate}
\item Given any crystal having at least $4$ modes, there is a crystal with the same modes and weights, and with the same $v$ and $\kappa$, with opposite conclusion for the criterion.

\item Any crystal in the relaxation time approximation, whose smallest rate is attained by a single pair $\{x,\bar{x}\}$, satisfies the criterion.

\item Consider crystals with $x\neq\bar{x}$ such that $\Omega_{xx}\to0$ and $c_x\to0$. Then the smallest odd eigenvalue, and the smallest nonzero even eigenvalue, go both to $0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We keep $\Omega$ on the odd functions, which fixes $\kappa$, and on the even functions orthogonal to $1$, which form a nonzero space, we replace it by a multiple of the identity. This multiple can be chosen smaller, or bigger, than the smallest odd eigenvalue.

(2) This is clear when there is only one pair, because all the nonconstant functions are odd. Otherwise, let $\Gamma_1<\Gamma_2\leq\Gamma_3\leq\ldots$ be the rates of the pairs. On the odd functions $\Omega$ is the multiplication by $\Gamma$, so its smallest odd eigenvalue is $\Gamma_1$. On the even functions $\Omega$ is the diagonal matrix with entries $\Gamma_1,\Gamma_2,\ldots$ minus a positive matrix of rank 1, which has nonzero components on each coordinate. Thus its eigenvalues $0=\lambda_1<\lambda_2\leq\ldots$ satisfy $\lambda_1<\Gamma_1<\lambda_2\leq\Gamma_2$, as desired.

(3) Here $\Omega_{xx}=\left<\Omega\delta_x,\delta_x\right>/c_x$. With $f=\delta_x\pm\delta_{\bar{x}}$, and $\Omega$ being positive, we have:
$$\left<\Omega f,f\right>\leq2\left<\Omega\delta_x,\delta_x\right>+2\left<\Omega\delta_{\bar{x}},\delta_{\bar{x}}\right>=4c_x\Omega_{xx}$$
For the sign $-$ we have $\left<f,f\right>=2c_x$, so the smallest odd eigenvalue is at most $2\Omega_{xx}$. For the sign $+$ we replace $f$ by $f-2c_x$, which is orthogonal to $1$, which does not change the left term, and which has squared norm $2c_x-4c_x^2$. So, we obtain the bound $2\Omega_{xx}/(1-2c_x)$, and this gives the result.
\end{proof}

The third assertion is relevant for the computations. In a big crystal the rates of the long acoustic phonons go to $0$, and when refining the mesh of wave vectors, both eigenvalues to be compared go to $0$. So, the conclusion can depend on the mesh, and on how the long phonons are treated. Also, the criterion does not guarantee the waves. In the model of Callaway, studied in section 8, when a small part $\rho>0$ of the collisions conserve the momentum, the heat current decays with rate $(1-\rho)\gamma$, while all the nonconstant even functions decay with rate $\gamma$. So, the criterion is satisfied, but we will see that in dimension 3 there are no waves, when $\rho$ is small.

\begin{center}
\begin{tikzpicture}[scale=1]
\foreach \d/\a in {0/1,7.2/0}{
\begin{scope}[xshift=\d cm]
\draw[->] (0,0)--(6,0) node[right]{\small $\lambda$};
\foreach \x/\h in {.9/1.5,1.9/1.1,2.8/.8,3.9/.5,4.9/.35} \draw[magenta,very thick] (\x,0)--(\x,\h);
\fill (0,0) circle(.07);
\end{scope}}
\foreach \x in {.35,.55,.75,1.3,2.3} \draw[blue,thick] (\x,0)--(\x,-.5);
\foreach \x in {8.45,8.8,9.45,10.5,11.6} \draw[blue,thick] (\x,0)--(\x,-.5);
\node at (3,-1){\small criterion not satisfied};
\node at (10.2,-1){\small criterion satisfied};
\end{tikzpicture}

\smallskip

{\footnotesize The same odd eigenvalues (up, with their masses in $\mu$), and different even eigenvalues (down).}
\end{center}

The program {\tt hardy.py} constructs pairs of crystals as in (1), with the same $\kappa$ up to $10^{-14}$, and tests (2) on 500 random examples.

\section{Elastic collisions and isotopes}

Natural germanium has 5 stable isotopes, and the atoms having different masses scatter the phonons, without changing their frequency. Let us first look at elastic collisions in general. For these, any function of the frequency is conserved, and this has the following consequence:

\begin{theorem}
Let $\Omega_0$ be a positive matrix, commuting with $x\to\bar{x}$, whose kernel contains all the functions of the frequency, and which is strictly positive on the odd functions. Assume also that there are at least $2$ frequencies. Then, for any $\Omega_1$ such that $\Omega=\Omega_0+\varepsilon\Omega_1$ is a collision matrix for $\varepsilon>0$, the criterion of Hardy fails for $\varepsilon$ small.
\end{theorem}

\begin{proof}
Let $f$ be a function of the frequency, which is not constant, and which is orthogonal to $1$, with norm one. This function is even, and $\left<\Omega f,f\right>=\varepsilon\left<\Omega_1f,f\right>$. So, the smallest nonzero eigenvalue of $\Omega$ on the even functions is at most $\varepsilon||\Omega_1||$. On the other hand, on the odd functions we have $\Omega\geq\delta-\varepsilon||\Omega_1||$, where $\delta>0$ is the smallest eigenvalue of $\Omega_0$ there. Thus for $\varepsilon<\delta/(2||\Omega_1||)$ the criterion fails.
\end{proof}

In practice the isotopes do not relax the long phonons, so the number $\delta$ in this proof depends on the mesh, and there is no explicit range of temperatures coming from this result. But the mechanism is clear. When the elastic collisions dominate, what is slow is the exchange of energy between different frequencies, and not the heat current. According to \cite{sea}, in germanium the isotopes prevent the regime dominated by normal collisions, unless the crystal is extremely pure. The program {\tt hardy.py} tests this theorem, with random collisions on 3 energies, and the criterion fails in most cases even for $\varepsilon=1$.

\begin{center}
\begin{tikzpicture}[scale=.95]
\foreach \d in {0,7.5}{\begin{scope}[xshift=\d cm]
\draw[brown!60] (0,0) circle(.7) (0,0) circle(1.35) (0,0) circle(2);
\foreach \r/\n in {.7/6,1.35/10,2/14} \foreach \i in {1,...,\n} \fill[black!60] ({360*\i/\n+8}:\r) circle(.05);
\end{scope}}
\draw[magenta,very thick,->] (30:2) arc(30:125:2);
\draw[magenta,very thick,->] (200:1.35) arc(200:330:1.35);
\draw[magenta,very thick,->] (80:.7) arc(80:210:.7);
\begin{scope}[xshift=7.5cm]
\draw[blue,very thick,->] (33:2)--(80:1.35);
\draw[blue,very thick,->] (152:1.35)--(188:.7);
\draw[blue,very thick,->] (308:.7)--(290:2);
\end{scope}
\node at (0,-2.4){\small elastic, fast};
\node at (7.5,-2.4){\small others, slow};
\end{tikzpicture}

\smallskip

{\footnotesize Modes on 3 energy levels. Elastic collisions mix the directions, but not the energies.}
\end{center}

We discuss now the collisions with the isotopes, by following Tamura \cite{tam}. We denote by $e_\sigma(x)\in\mathbb C^3$ the displacement of the atom $\sigma\in\{1,2\}$ of the cell, in the mode $x$, normalized by $\sum_\sigma|e_\sigma(x)|^2=1$. The rate at which the mode $x$ goes to $y$ is proportional to
$$\omega_x^2\,\sum_\sigma|\left<e_\sigma(x),e_\sigma(y)\right>|^2\,\delta(\omega_x-\omega_y)$$
with the constant involving the variance $g$ of the relative masses of the isotopes, which is $g=5.87\cdot10^{-4}$ in natural germanium \cite{apa}. The corresponding matrix is of the form $\Omega f=\Gamma f-Kf$, with $K$ being given by the above numbers. In the case of germanium, we have:

\begin{theorem}
In germanium, in the limit of fine meshes, the collisions with the isotopes satisfy
$$\Omega v=\Gamma v\quad,\quad\Gamma(x)=\frac{\pi}{6}\,g\,\omega_x^2D(\omega_x)$$
for the velocity $v$ in any direction, with $D$ being the density of modes per atom, of mass $3$.
\end{theorem}

\begin{proof}
We have to prove that $\sum_y|\left<e_\sigma(x),e_\sigma(y)\right>|^2v_i(y)=0$, with the sum being over the modes $y$ having a given frequency, for any $\sigma$ and any direction $i$. For this purpose, consider the matrices
$$M_i=\sum_yv_i(y)\,e_\sigma(y)e_\sigma(y)^*$$
which are self-adjoint. The reversal of the wave vector changes the sign of $v_i(y)$, and replaces $e_\sigma(y)$ by its complex conjugate, up to a phase. Thus $\overline{M}_i=-M_i$, so that $M_i$ is purely imaginary, and antisymmetric. Thus $(M_i)_{jk}=\sqrt{-1}\sum_mt_{im}\varepsilon_{jkm}$, with $t$ being a real $3\times3$ matrix.

The symmetries of the crystal which fix an atom of type $\sigma$ form the group $T_d$ of the tetrahedron, and if $R$ is such a symmetry, then $t$ must satisfy $RtR^t=\det(R)t$, because $v$ is a vector, and $\varepsilon_{jkm}$ transforms with a sign $\det(R)$. By using the rotations in $T_d$, which act irreducibly, we obtain $t=\lambda1$. But $T_d$ contains also reflections, with $\det(R)=-1$, and so $\lambda=-\lambda$, and $t=0$.

The formula of $\Gamma$ is the one in \cite{tam}, and follows by the same method. Indeed, $\sum_ye_\sigma(y)e_\sigma(y)^*$ is invariant under $T_d$, so it is a multiple of the identity, and the 2 atoms of the cell being equivalent, its trace is the same for $\sigma=1,2$. When there are several modes with the same wave vector and frequency, all of them must be included in the sums.
\end{proof}

The same proof works for the functions of type $f(\omega_x)v(x)$. Thus, for the isotopes alone, the measure $\mu$ is the distribution of $\Gamma$ with respect to the weights $c_xv(x)^2$, exactly as in the relaxation time approximation, although this approximation is not true for the even functions. The program {\tt isotopes.py} checks the cancellation, by summing over the 48 images of random wave vectors, with the phonons of section 11, and the result is 0 up to $10^{-11}$.

\section{Flying close to the surface}

We go back now to the problem of the heated surface, without assuming that the wavelengths are long. We assume that the surface reflects the phonons as a mirror, so that a phonon $x$ arriving there becomes $\bar{x}$. This is the case where everything can be computed:

\begin{proposition}
For a mirror surface, and a source $S=e^{st}e^{-z/l}/l$, the temperature of the surface is $T_0(s)e^{st}$ with
$$T_0(s)=\frac{1}{\pi}\int_{-\infty}^\infty\frac{\chi(q,s)}{1+q^2l^2}\,dq$$
and its delay satisfies $|\varphi(\omega)|<\pi/2$, for any $\omega>0$.
\end{proposition}

\begin{proof}
We have to solve the equation of Boltzmann for $z>0$, with the condition $u(0,x)=u(0,\bar{x})$. We set $u(-z,x)=u(z,\bar{x})$. This extension is continuous at $z=0$, and since $\Omega$ commutes with $x\to\bar{x}$, and $v$ changes its sign, it satisfies the same equation for $z<0$, with the source $S(|z|)$. So, we have a problem on the whole line, and the Fourier transform gives the formula.

For the last assertion, let $u=(i\omega+\Omega+iqv)^{-1}1$. The real part of $\chi(q,i\omega)=\left<u,(i\omega+\Omega+iqv)u\right>$ is then $\left<\Omega u,u\right>\geq0$, with equality only when $u$ is constant, which is impossible for $q\neq0$. Thus $T_0(i\omega)$ has positive real part.
\end{proof}

We can now discuss the low frequencies. We denote by $\kappa(q)=\kappa(q,0)$ the conductivity at wavelength $2\pi/q$ and at zero frequency, and we have:

\begin{theorem}
For a mirror surface, and with $l>0$, the delay at low frequencies is given by
$$\varphi(\omega)=\frac{\pi}{4}-(\xi-l)\sqrt{\frac{\omega}{2\alpha}}+O(\omega)\quad,\quad\xi=\frac{1}{\pi}\int_{-\infty}^\infty\left(\frac{\alpha}{\kappa(q)}-1\right)\frac{dq}{q^2(1+q^2l^2)}$$
and we have $\xi\geq0$, with equality precisely when the function $v\cdot\Omega_-^{-1}v$ is constant.
\end{theorem}

\begin{proof}
We first study $\kappa(q)=\left<(\Omega_-+q^2A)^{-1}v,v\right>$, where $A=v\,\Omega_+^{-1}Pv$ is a positive matrix, as in Theorem 1.3. The matrix $\Omega_-+q^2A$ increases with $q^2$, and so $\kappa(q)$ decreases, and $\kappa(q)\leq\kappa(0)=\alpha$. Also $\kappa(q)=\alpha+O(q^2)$ for $q$ small, and $1/\kappa(q)=O(q^2)$ for $q$ big. Indeed, with $w=\Omega_-^{-1}v$ we have $1/\kappa(q)\leq\left<(\Omega_-+q^2A)w,w\right>/\alpha^2$, by the Cauchy-Schwarz inequality. So, the integral converges, and $\xi\geq0$. We have $\xi=0$ when $\kappa(q)=\alpha$ for all $q$, and by taking the derivative with respect to $q^2$ at 0 this gives $\left<Aw,w\right>=0$, so $P(vw)=0$, and so $vw$, which is even, is constant. Conversely, if $vw$ is constant then $Aw=0$, so $(\Omega_-+q^2A)w=v$, and $\kappa(q)=\left<w,v\right>=\alpha$.

Consider now the temperature, for $Re(s)\geq0$, and let $R(q,s)=\chi(q,s)-1/(s+\alpha q^2)$. For $|q|\geq\delta>0$ the matrices $\Omega+iqv$ have uniformly bounded inverses. Indeed, otherwise we would have unit vectors $u_n$ and numbers $|q_n|\geq\delta$ with $(\Omega+iq_nv)u_n\to0$. The real part gives $\left<\Omega u_n,u_n\right>\to0$, so $u_n$ converges, on a subsequence, to a nonzero constant, and by dividing by $q_n$ we obtain $v=0$, contradiction. Thus on this region $R(q,s)=R(q,0)+O(|s|)$. Close to $q=0$ we have $\kappa(q,s)=\alpha+O(|s|+q^2)$, with bounded derivative with respect to $s$, and so:
$$R(q,s)=\frac{q^2(\alpha-\kappa(q,s))}{(s+\alpha q^2)(s+q^2\kappa(q,s))}=O(1)\quad,\quad\frac{\partial R}{\partial s}=O\left(\frac{1}{|s|+q^2}\right)$$
By integrating over $q$, and then from $0$ to $s$, we conclude that replacing $R(q,s)$ by $R(q,0)$ costs $O(\sqrt{|s|})$ in the formula of Proposition 6.1, which gives:
$$T_0(s)=\frac{1}{\sqrt{s\alpha}(1+l\sqrt{s/\alpha})}+\frac{1}{\pi}\int_{-\infty}^\infty\left(\frac{1}{q^2\kappa(q)}-\frac{1}{q^2\alpha}\right)\frac{dq}{1+q^2l^2}+O(\sqrt{|s|})=\frac{1}{\sqrt{s\alpha}}+\frac{\xi-l}{\alpha}+O(\sqrt{|s|})$$
Now for $s=i\omega$ we obtain
$$T_0(i\omega)=\frac{e^{-i\pi/4}}{\sqrt{\omega\alpha}}\left(1+(\xi-l)\sqrt{\frac{\omega}{\alpha}}\,e^{i\pi/4}+O(\omega)\right)$$
and the imaginary part of $e^{i\pi/4}$ being $1/\sqrt{2}$, this gives the formula of $\varphi=-\arg T_0$.
\end{proof}

Here $l$ is fixed, and for $l\to0$ the length $\xi$ can go to $\infty$, when there are modes with zero velocity. By comparing with Theorem 2.3, we see that the free flight of the phonons gives a term of order $\sqrt{\omega}$, having the sign opposite to that of the depth $l$, while the relaxation time appears only at the next order. So, when $\xi>l$ the delay is smaller than $45^\circ$ right from the beginning. This happens whenever $l$ is small enough, provided that $v\cdot\Omega_-^{-1}v$ is not constant, because $\xi$ increases when $l$ decreases. It was argued in \cite{bea} that the free flight, which makes the conduction less efficient, can only increase the delay. What we see here is that close to the surface the effect is the opposite one: the heat leaves with more difficulty, and this increases the part of the temperature which follows the source without delay.

The length $\xi$ can be computed as well without integrals, as follows:

\begin{theorem}
Let $h=\Omega_-^{-1/2}v/\sqrt{\alpha}$, which is a unit vector, and $W=\Omega_+^{-1/2}Pv\,\Omega_-^{-1/2}$. For $l>0$ we have
$$\xi=\left<(l+\sqrt{B})^{-1}b,b\right>\quad,\quad b=Wh\quad,\quad B=W(1-hh^*)W^*$$
and when $b\neq0$ this is strictly decreasing in $l$, with $\xi=l$ for exactly one value of $l$.
\end{theorem}

\begin{proof}
We have $\kappa(q)/\alpha=\left<(1+q^2W^*W)^{-1}h,h\right>$. By decomposing the space into the multiples of $h$ and their orthogonal, and eliminating the second part, with $Q=1-hh^*$ we obtain:
$$\frac{\alpha}{\kappa(q)}=1+q^2\left<b,b\right>-q^4\left<(1+q^2QW^*WQ)^{-1}QW^*b,QW^*b\right>=1+q^2\left<(1+q^2B)^{-1}b,b\right>$$
Thus in the formula of Theorem 6.2 we must integrate $(1+q^2B)^{-1}/(1+q^2l^2)$, and for an eigenvalue $d^2$ of $B$ the integral, divided by $\pi$, is $1/(l+d)$. The other assertions are clear.
\end{proof}

Let us compute $\xi$ in the simplest case, of a gas of phonons with one speed $v_0$ in all the directions of space, where the sums become integrals, in the relaxation time approximation, with one rate $1/\tau$. The mean free path is $\Lambda=v_0\tau$, and $\alpha=v_0\Lambda/3$, and with $a(q)=\arctan(q\Lambda)/(q\Lambda)$ we have:
$$\chi(q,0)=\frac{1}{q^2\kappa(q)}=\frac{\tau a(q)}{1-a(q)}$$
For $q$ big this is about $\pi\tau/(2q\Lambda)$, so that for $l\to0$ the integral diverges as a logarithm, and we obtain $\xi=(\Lambda/3)(\ln(\Lambda/l)-C+o(1))$, with $C\simeq0.286$. Here are the values, given by {\tt slip.py}:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$l/\Lambda$&0.001&0.01&0.0668&0.1&0.2&0.3&0.5\\
\hline
$\xi/\Lambda$&2.208&1.445&0.838&0.718&0.525&0.424&0.313\\
\hline
\end{tabular}
\end{center}

We have $\xi=l$ for $l=0.374\Lambda$. With the constants used in \cite{hzh} for germanium at 300 K, namely $v_0=440$ m/s and $\tau=0.5$ ns, we have $\Lambda=220$ nm, and with $l=14.7$ nm this gives $\xi=184$ nm, which is much bigger than $l$.

\begin{center}
\begin{tikzpicture}[xscale=3,yscale=1.5]
\draw[->] (-3,0)--(.5,0) node[right]{\small $l/\Lambda$};
\draw[->] (-3,0)--(-3,2.5);
\foreach \x/\t in {-3/0.001,-2/0.01,-1/0.1,0/1} \draw (\x,.04)--(\x,-.04) node[below]{\small \t};
\foreach \y in {1,2} \draw (-2.98,\y)--(-3.02,\y) node[left]{\small \y};
\draw[magenta,very thick] plot coordinates {(-3.000,2.208)(-2.925,2.150)(-2.850,2.093)(-2.775,2.035)(-2.700,1.978)(-2.625,1.921)(-2.550,1.863)(-2.475,1.806)(-2.400,1.749)(-2.325,1.692)(-2.250,1.634)(-2.175,1.577)(-2.100,1.520)(-2.025,1.464)(-1.950,1.407)(-1.875,1.350)(-1.800,1.294)(-1.725,1.238)(-1.650,1.182)(-1.575,1.127)(-1.500,1.071)(-1.425,1.017)(-1.350,0.962)(-1.275,0.909)(-1.200,0.855)(-1.125,0.803)(-1.050,0.752)(-0.975,0.701)(-0.900,0.651)(-0.825,0.603)(-0.750,0.556)(-0.675,0.511)(-0.600,0.467)(-0.525,0.425)(-0.450,0.386)(-0.375,0.348)(-0.300,0.312)(-0.225,0.279)(-0.150,0.248)(-0.075,0.219)(0.000,0.193)(0.075,0.169)(0.150,0.148)(0.225,0.128)(0.300,0.111)};
\draw[blue,thick,domain=-3:.3,samples=60] plot (\x,{10^(\x)});
\draw[dashed] (-.427,0)--(-.427,.374);
\fill (-.427,.374) circle(.018 and .036);
\node[magenta] at (-2.2,1.95){\small $\xi/\Lambda$};
\node[blue] at (.15,2.15){\small $l/\Lambda$};
\node at (-.43,-.22){\small 0.374};
\end{tikzpicture}

\smallskip

{\footnotesize The length $\xi$, for a gas with one speed and one rate. At the left of the point, the delay decreases.}
\end{center}

For this gas, the delay computed by using Proposition 6.1, with the above constants, has its minimum at about $33^\circ$, close to 110 MHz, and then increases to $90^\circ$. See \cite{hmi}, \cite{vmi} for other exact computations with exponential sources, and for the logarithm.

There is a limitation in the above results, coming from the fact that we consider finite crystals. When there are phonons whose rates go to 0, the length $\xi$ can become infinite. For instance, take $v=\pm1$, with the modes being indexed by $\nu\in(0,1)$ with weight $3\nu^2d\nu$, in the relaxation time approximation, with $\Gamma=\nu^2$. Then $\alpha=3$, and by using $3\int_0^1\nu^2(\nu^2+z)^{-1}d\nu=3-(3\pi/2)\sqrt{z}+O(z)$ with $z=\pm iq$ we obtain $\alpha/\kappa(q)-1\simeq(\pi/(2\sqrt{2}))\sqrt{q}$ for $q$ small. Thus the integral in Theorem 6.2 diverges at 0, and $\xi=\infty$. So, for a true crystal, with its long phonons, the above formula must be used with care.

\section{Reflection at random angles}

We consider now a surface which reflects the phonons in random directions. We do this for the gas at the end of the previous section, with one speed $v_0$ and one rate $1/\tau$. At $z=0$ the phonons leaving the surface have then the same temperature in all directions, chosen such that no heat crosses the surface. This is the situation considered in \cite{hzh}, where the equation is solved numerically. We will see that there is an exact solution.

For $0<w\leq1$ we use the function $H$ of Chandrasekhar \cite{cha}, \cite{dmc}, given for $Re(m)>0$ by:
$$H_w(m)=\exp\left(-\frac{m}{\pi}\int_0^\infty\ln\left(1-w\,\frac{\arctan k}{k}\right)\frac{dk}{1+m^2k^2}\right)$$
This function satisfies the following equation, which is equivalent to its definition, and which extends to the complex values of $w$ that we will need, by analyticity:
$$H_w(m)=1+\frac{w}{2}\,mH_w(m)\int_0^1\frac{H_w(x)}{m+x}\,dx$$
In the theory of the diffusion of light $w$ is the probability for a photon to survive a collision. In our case no phonon is lost, but at frequency $\omega$ there is a complex parameter playing this role:

\begin{theorem}
For a gas with one speed $v_0$ and one rate $1/\tau$, with $\Lambda=v_0\tau$, and with a surface reflecting the phonons in random directions, the temperature of the surface is given by
$$T_0(s)=\frac{\tau}{\Lambda}\left(\frac{H_w(bL)-1}{L}+\frac{2b^2(1-r)(1-rH_w(bL))}{rh}\right)$$
where $L=l/\Lambda$, $b=1+s\tau$, $w=1/b$, $r=\sqrt{1-w}$ and $h=\int_0^1xH_w(x)dx$.
\end{theorem}

\begin{proof}
We can assume $\Lambda=\tau=1$. With $x\in[-1,1]$ being the cosine of the angle with the direction $z$, we have $(b+x\partial_z)u=F$ with $F=T+S$, and $T=\left<u,1\right>$. We denote by $A$ the temperature of the phonons leaving the surface. By integrating along the trajectories, and then over $x$, we obtain an equation $F=S+K_b(F)+A\psi_b$, with:
$$K_b(F)(z)=\frac{1}{2}\int_0^\infty\int_0^1e^{-b|z-z'|/x}\,\frac{dx}{x}\,F(z')dz'\quad,\quad\psi_b(z)=\frac{1}{2}\int_0^1e^{-bz/x}dx$$
For $Re(s)\geq0$, $s\neq0$, the norm of $K_b$ on the bounded functions is smaller than 1, by the strict triangle inequality when $s$ is imaginary. So, for $A$ given the solution is analytic in $s$, and it is enough to do the computation for $s>0$, and then to use analytic continuation. With $y=bz$ the equation becomes
$$F=S+w\,K(F)+\frac{A}{2}\int_0^1e^{-y/x}dx\quad,\quad K(F)(y)=\frac{1}{2}\int_0^\infty\int_0^1e^{-|y-y'|/x}\,\frac{dx}{x}\,F(y')dy'$$
with $S=e^{-y/(bl)}/l$. Let $\phi_m$ be the solution of $\phi=e^{-y/m}+wK(\phi)$. It is well known from \cite{cha} that
$$\phi_m(0)=H_w(m)\quad,\quad\int_0^\infty\phi_m(y)e^{-y/x}dy=\frac{mx}{m+x}\,H_w(m)H_w(x)$$
and $F=\phi_{bl}/l+(A/2)\int_0^1\phi_xdx$, so, by using $T=F-S$:
$$T_0(s)=\frac{H_w(bl)-1}{l}+\frac{A}{2}\int_0^1H_w(x)dx$$
It remains to compute $A$. The phonons arriving at the surface with angle $x$ have temperature $u=x^{-1}\int_0^\infty wF(y)e^{-y/x}dy$, and since no heat crosses the surface, we must have $A/2=\int_0^1xu\,dx$. By integrating the equation of $H_w$ with respect to $m\in[0,1]$ we obtain $(w/2)\int_0^1H_w=1-r$, and by using again this equation, we obtain:
$$\frac{w}{2}\,H_w(m)\int_0^1\frac{xH_w(x)}{m+x}\,dx=1-rH_w(m)$$
Thus the first term of $F$ contributes to $\int_0^1xu\,dx$ with $2b(1-rH_w(bl))$, and the second one with $A\int_0^1x(1-rH_w(x))dx=A/2-Arh$. We conclude that $Arh=2b(1-rH_w(bl))$, and by plugging this into the formula of $T_0$, with $\int_0^1H_w=2b(1-r)$, we obtain the result. Here $h\neq0$, for any $s$ as above. Indeed $|H_w|\leq H_{|w|}$ on $[0,1]$, so $|1-1/H_w(m)|\leq(|w|/2)\int_0^1H_{|w|}=1-\sqrt{1-|w|}<1$, and so $1/H_w$ has positive real part on $[0,1]$, and $H_w$ too.
\end{proof}

The program {\tt surface.py} computes this, and compares the result with a direct solution of the equation, with 40 and 120 directions in each half-space, and with all the 5 digits being the same. At low frequencies we obtain the following analogue of Theorem 6.2:

\begin{theorem}
In the above situation, the delay at low frequencies is given by the formula
$$\varphi(\omega)=\frac{\pi}{4}-(\xi-l)\sqrt{\frac{\omega}{2\alpha}}+O(\omega)$$
where, with $H=H_1$, and with $C=0.7104\ldots$ being the constant of Hopf,
$$\xi=l+\Lambda\left(C-\frac{1}{\sqrt{3}}-\frac{H(L)}{\sqrt{3}}+\frac{H(L)-1}{3L}\right)$$
and when $l\to0$ we have $\xi\simeq(\Lambda/6)\ln(\Lambda/l)$, which is half of the value for the mirror.
\end{theorem}

\begin{proof}
We set again $\Lambda=\tau=1$, so that $\alpha=1/3$. With $f=\arctan(k)/k$ and $w=1-r^2$ we have $1-wf=(1-f)(1+r^2f/(1-f))$. Since $f/(1-f)-3/k^2$ is bounded, replacing $f/(1-f)$ by $3/k^2$ changes the logarithm by $O(r^2)$, uniformly in $k$, and we obtain
$$\ln\frac{H_w(m)}{H(m)}=-\frac{m}{\pi}\int_0^\infty\ln\left(1+\frac{3r^2}{k^2}\right)\frac{dk}{1+m^2k^2}+O(r^2)=-\ln(1+\sqrt{3}\,rm)+O(r^2)$$
so that $H_w(m)=H(m)(1-\sqrt{3}\,rm+O(r^2))$. The integral of $xH(x)$ over $[0,1]$ is $2/\sqrt{3}$, and the quotient of the integrals of $x^2H(x)$ and $xH(x)$ is $C$ \cite{cha}, so $1/h=(\sqrt{3}/2)(1+\sqrt{3}\,Cr+O(r^2))$. Since $r=\sqrt{s}+O(s^{3/2})$, we obtain:
$$T_0(s)=\frac{\sqrt{3}}{\sqrt{s}}+\frac{H(L)-1}{L}-\sqrt{3}-\sqrt{3}H(L)+3C+O(\sqrt{s})$$
The first term is $1/\sqrt{s\alpha}$, and the rest is $(\xi-l)/\alpha$, with $\xi$ as in the statement. Thus we can conclude as in the proof of Theorem 6.2. When $L\to0$ the equation of $H$ gives $H(L)-1\simeq(L/2)\ln(1/L)$, and this gives the last assertion.
\end{proof}

It is not clear from this formula what the sign of $\xi$ is, and the answer here is as follows:

\begin{theorem}
In the above situation there is a positive measure $\sigma$ on $[0,1]$ such that
$$\frac{\xi}{\Lambda}=\int_0^1\left(1+\frac{1}{\sqrt{3}\,t}\right)\frac{d\sigma(t)}{L+t}$$
and so $\xi$ is positive, strictly decreasing in $l$, and goes to $0$ for $l\to\infty$.
\end{theorem}

\begin{proof}
Let $X\in[0,1]$ be a random variable with density $(\sqrt{3}/2)xH(x)$. We have $E(X)=C$, and the last displayed formula in the proof of Theorem 7.1, with $w=1$ and $r=0$, reads $H(L)/\sqrt{3}=1/E((L+X)^{-1})$. Let us set:
$$\Delta(L)=L+C-\frac{H(L)}{\sqrt{3}}=E(L+X)-\frac{1}{E((L+X)^{-1})}$$
By decomposing $L^2([0,1])$, with respect to the law of $X$, into the constants and their orthogonal, with projection $P$, the inverse of the average of $(L+X)^{-1}$ is the corresponding Schur complement, and so $\Delta(L)=\left<(L+PXP)^{-1}PX1,PX1\right>=\int d\sigma(t)/(L+t)$, with $\sigma\neq0$ being a positive measure on $[0,1]$. Now since $H(0)=1$, the formula in Theorem 7.2 reads
$$\frac{\xi}{\Lambda}=\Delta(L)+\frac{\Delta(0)-\Delta(L)}{\sqrt{3}\,L}$$
with $\Delta(0)=C-1/\sqrt{3}$ being finite, and this gives the result.
\end{proof}

In particular we have $\xi=l$ for exactly one value of $l$. Here are some values of $\xi$, compared with those for the mirror:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$l/\Lambda$&0.001&0.01&0.0668&0.1&0.2&0.3&0.5\\
\hline
$\xi/\Lambda$, mirror&2.208&1.445&0.838&0.718&0.525&0.424&0.313\\
\hline
$\xi/\Lambda$, random&1.065&0.688&0.395&0.337&0.246&0.199&0.146\\
\hline
\end{tabular}
\end{center}

We have $\xi=l$ for $l=0.230\Lambda$. With the constants in \cite{hzh} the delay has its minimum at about $33^\circ$ again, but between 200 and 300 MHz, instead of 110 MHz. Here is the picture, with these constants:

\begin{center}
\begin{tikzpicture}[xscale=2,yscale=.95]
\draw[->] (5,0)--(10.3,0) node[right]{\small $f$};
\draw[->] (5,0)--(5,5.4) node[above]{\small $\varphi$};
\foreach \x/\t in {6/1,7/10,8/100,9/1000,10/10000} \draw (\x,.06)--(\x,-.06) node[below]{\small \t};
\foreach \y/\t in {0/0,1/15,2/30,3/45,4/60,5/75} \draw (5.03,\y)--(4.97,\y) node[left]{\small $\t^\circ$};
\draw[dashed] (5,3)--(10,3);
\draw[brown,thick] plot coordinates {(5.000,3.005)(5.125,3.006)(5.250,3.006)(5.375,3.007)(5.500,3.008)(5.625,3.009)(5.750,3.010)(5.875,3.011)(6.000,3.011)(6.125,3.012)(6.250,3.013)(6.375,3.013)(6.500,3.012)(6.625,3.011)(6.750,3.008)(6.875,3.003)(7.000,2.996)(7.125,2.984)(7.250,2.968)(7.375,2.945)(7.500,2.912)(7.625,2.867)(7.750,2.805)(7.875,2.723)(8.000,2.615)(8.125,2.480)(8.250,2.318)(8.375,2.139)(8.500,1.963)(8.625,1.820)(8.750,1.740)(8.875,1.751)(9.000,1.868)(9.125,2.100)(9.250,2.441)(9.375,2.871)(9.500,3.353)(9.625,3.838)(9.750,4.285)(9.875,4.668)(10.000,4.979)};
\draw[blue,thick] plot coordinates {(5.000,2.938)(5.125,2.929)(5.250,2.918)(5.375,2.906)(5.500,2.892)(5.625,2.876)(5.750,2.859)(5.875,2.839)(6.000,2.816)(6.125,2.790)(6.250,2.762)(6.375,2.731)(6.500,2.696)(6.625,2.658)(6.750,2.616)(6.875,2.572)(7.000,2.525)(7.125,2.475)(7.250,2.425)(7.375,2.375)(7.500,2.327)(7.625,2.283)(7.750,2.245)(7.875,2.216)(8.000,2.199)(8.125,2.199)(8.250,2.217)(8.375,2.258)(8.500,2.325)(8.625,2.421)(8.750,2.547)(8.875,2.705)(9.000,2.897)(9.125,3.124)(9.250,3.385)(9.375,3.675)(9.500,3.988)(9.625,4.307)(9.750,4.617)(9.875,4.899)(10.000,5.142)};
\draw[magenta,very thick] plot coordinates {(5.000,2.973)(5.125,2.969)(5.250,2.964)(5.375,2.958)(5.500,2.952)(5.625,2.945)(5.750,2.936)(5.875,2.926)(6.000,2.915)(6.125,2.902)(6.250,2.887)(6.375,2.870)(6.500,2.851)(6.625,2.829)(6.750,2.803)(6.875,2.774)(7.000,2.741)(7.125,2.704)(7.250,2.663)(7.375,2.616)(7.500,2.565)(7.625,2.509)(7.750,2.450)(7.875,2.389)(8.000,2.328)(8.125,2.272)(8.250,2.226)(8.375,2.197)(8.500,2.193)(8.625,2.222)(8.750,2.290)(8.875,2.402)(9.000,2.564)(9.125,2.775)(9.250,3.036)(9.375,3.343)(9.500,3.684)(9.625,4.043)(9.750,4.396)(9.875,4.720)(10.000,5.001)};
\node[brown] at (8.55,1.55){\small telegraph};
\node[blue] at (6.6,2.3){\small mirror};
\node[magenta] at (7.1,3.25){\small random};
\end{tikzpicture}

\smallskip

{\footnotesize Delay for a gas with one speed and one rate, and for the telegraph equation. Here $f$ is in MHz.}
\end{center}

We can see that the telegraph equation is not a good approximation here, even though there is only one rate. Its delay remains at $45^\circ$ up to about 10 MHz, while for the gas the decrease starts much earlier, as predicted by Theorem 7.2. The surface matters as well, but less than the free flight itself.

We discuss now an arbitrary crystal, with all the velocities being nonzero, and a surface which reflects a part $p\in[0,1]$ of the phonons as a mirror, and the rest in random directions. So, if $A$ is the temperature of these latter phonons, the condition at the surface is $u(0,x)=pu(0,\bar{x})+(1-p)A$ for $v(x)>0$, with $A$ being chosen such that no heat crosses the surface. We write the even and the odd functions as functions on the set $\{v>0\}$, we denote by $\Omega_e,\Omega_-$ the restrictions of $\Omega$, with $\Omega_e$ including now the constants, and we set:
$$M=v\,\Omega_-^{-1}v\quad,\quad Lf=vf-\frac{\left<f,v\right>}{\left<1,v\right>}\,v\quad,\quad S_l=M^{-1/2}f_l(M^{-1/2}\Omega_eM^{-1/2})M^{-1/2}$$
Here $f_l(x)=1/(\sqrt{x}(1+l\sqrt{x}))$ for $x>0$, and $f_l(0)=0$. Observe that $L$ is positive, with $L1=0$.

\begin{theorem}
In the above situation, with $k=(1-p)/(1+p)$ and $l>0$, the formula in Theorem 7.2 holds, with:
$$\xi=\alpha\left<(1+kS_0L)^{-1}S_l1,1\right>$$
In the limit $l\to0$ we have $\xi>0$, and $\xi$ strictly decreases when the surface becomes rougher, meaning when $p$ decreases, unless $v\cdot\Omega_-^{-1}v$ is constant, where $\xi=0$ for any $l,p$. For $l>0$ and $p=0$ there are crystals with $\xi<0$.
\end{theorem}

\begin{proof}
Let $e,o$ be the even and the odd parts of $u$. By extending $e$ to an even function of $z$, and $o$ to an odd one, $o$ has a jump $2o(0)$ at $z=0$, and by the Fourier transform we obtain:
$$e(0)=G_l1+G_0(v\,o(0))\quad,\quad G_l=\frac{1}{\pi}\int_{-\infty}^\infty\left(s+\Omega_e+q^2v(s+\Omega_-)^{-1}v\right)^{-1}\frac{dq}{1+q^2l^2}$$
The condition at the surface gives $v\,o(0)=-kLe(0)$, by using $\left<v,o(0)\right>=0$ for computing $A$. Thus we have $e(0)=(1+kG_0L)^{-1}G_l1$. Now let $E$ be the projection on the constants. The matrix $M^{-1/2}\Omega_eM^{-1/2}$ has kernel spanned by $M^{1/2}1$, of squared norm $\alpha$, and for $s$ small this gives an eigenvalue $s/\alpha+O(s^2)$. Since for $x>0$ the integral of $1/((x+q^2)(1+q^2l^2))$, divided by $\pi$, is $f_l(x)$, we obtain:
$$G_l=\frac{E}{\sqrt{\alpha s}}-\frac{l}{\alpha}E+S_l+O(\sqrt{|s|})$$
We have $EL=0$ and $L1=0$, and $1+kS_0L$ is invertible, because $S_0,L\geq0$. So, the temperature $T_0(s)=\left<e(0),1\right>$ is $1/\sqrt{\alpha s}-l/\alpha+\left<(1+kS_0L)^{-1}S_l1,1\right>+O(\sqrt{|s|})$, which gives the formula.

For $l\to0$ we set $X=S_0^{1/2}$, $f=X1$ and $Y=XLX\geq0$, and we obtain $\xi=\alpha\left<(1+kY)^{-1}f,f\right>$, which is positive when $f\neq0$. The derivative with respect to $k$ is $-\alpha||Y^{1/2}(1+kY)^{-1}f||^2$, and it vanishes when $Yf=0$, which means $LS_01=0$, so that $S_01$ is constant. But $S_01$ is orthogonal to $M1$, whose scalar product with 1 is $\alpha\neq0$, so this constant is 0, and $f=0$. Finally, $f=0$ means that $M^{-1/2}1$ is proportional to $M^{1/2}1$, so that the function $M1=v\cdot\Omega_-^{-1}v$ is constant, and in this case $S_l1=0$ for any $l$.

Finally, for $l>0$ consider the crystal with 6 modes of equal weights, with $v=5,2,1$ on $\{v>0\}$, with $\Omega_-$ being diagonal, with entries $10,1,1000$, and with:
$$\Omega_e=\begin{pmatrix}1&-1&0\\-1&101&-100\\0&-100&100\end{pmatrix}$$
For $l=1$ and $p=0$ the above formula gives $\xi=-0.0061$, while for the mirror we have $\xi=0.0148$.
\end{proof}

The program {\tt crystals.py} compares this formula with a direct solution of the equation, for 300 random crystals, and also for the above example. So, the free flight of the phonons can even increase the delay, but only when the heat enters at a certain depth, and when the surface is rough. For the gas with one rate this does not happen, by Theorem 7.3.

\section{Waves of temperature}

We have seen that the delay drops below $45^\circ$ in all the cases, so it cannot be used for deciding whether there are waves. A more direct way is to fix the wavelength. Assume that the temperature is at $t=0$ of the form $\Theta+\varepsilon\cos(qz)$, with $q>0$, as in the experiments with thermal gratings \cite{cea}, \cite{mjn}. Then the amplitude at later times is given by
$$T(q,t)=\left<e^{-t(\Omega+iqv)}1,1\right>$$
and the modes are the eigenvalues $-s$ of $\Omega+iqv$. For a finite set $X$ there are always modes with $s$ not real when $q$ is big, due to the free flight of the phonons, so we must look at models where the free flight can be separated from the rest. For this purpose we consider isotropic gases, where all the directions of a space of dimension $d$ are allowed, with the speeds and the rates not depending on the direction. The free flight gives then the continuous spectrum, and what we call waves are the modes with $s$ not real which are separated from it, and which decay slower.

Let $c$ be the cosine of the angle between the direction of the phonon and the direction of the grating. In dimension $d\geq2$ the law of $c$ has density proportional to $(1-c^2)^{(d-3)/2}$ on $[-1,1]$, and we can use this as a definition for any real number $d\geq2$. We denote by $\left<\,,\right>$ the corresponding scalar product, and for $Re(a)>0$ we set:
$$I(a)=\left<\frac{1}{a+ic}\,,1\right>$$
In dimension 2 we have $I(a)=(1+a^2)^{-1/2}$, and in dimension 3 we have $I(a)=\arctan(1/a)$. We first have:

\begin{theorem}
Consider an isotropic gas in dimension $d\geq2$, with speeds $v_1,\ldots,v_n>0$ and collision rates $\Gamma_1,\ldots,\Gamma_n>0$, in the relaxation time approximation. Then for any $q>0$, all the modes with
$$Re(s)>-\min_i\Gamma_i$$
have $s$ real, and there is at most one such mode.
\end{theorem}

\begin{proof}
For a mode we have $(s+\Gamma+iqv)u=\lambda\Gamma$ with $\lambda=\left<u,\Gamma\right>/\left<1,\Gamma\right>$. If $\lambda=0$ then $u=0$, so by rescaling we can assume $\lambda=1$, and the condition is $E(s)=0$, where
$$E(s)=\sum_ic_i\left(\Gamma_i-\Gamma_i^2I_i\right)\quad,\quad I_i=\frac{1}{qv_i}\,I\left(\frac{s+\Gamma_i}{qv_i}\right)$$
with $c_i$ being the weights. Let us prove that we have $Im\,I(a)<0$, for $Re(a)>0$ and $Im(a)>0$. For $d=2$ the number $1+a^2$ has positive imaginary part, and so has its square root, which gives the result. For $d>2$ the law of $c$ is that of $Uc_2$, with $c_2$ being the cosine in dimension 2, and with $U\in[0,1]$ being independent of it, with density proportional to $U(1-U^2)^{(d-4)/2}$. Thus $I(a)$ is the average of $(U^2+a^2)^{-1/2}$, and we can conclude as before.

We conclude that for $Im(s)>0$ we have $Im\,E(s)>0$, and so $E(s)\neq0$, and the same holds for $Im(s)<0$, by conjugation. Finally, the same formulas show that for $s$ real the functions $I_i$ are strictly decreasing, so $E$ is strictly increasing, and has at most one zero.
\end{proof}

The program {\tt dimension.py} checks the sign of $Im\,E(s)$, for 300 random gases with 5 speeds and rates, and tests the other results in this section, and in the next 2 sections. In dimension 1 we have $c=\pm1$ and $I(a)=a/(1+a^2)$, whose imaginary part can have any sign, and there are waves, as for the telegraph equation.

So, an isotropic gas of dimension 2 or 3 needs another type of collisions for having waves, and the usual ones are those conserving the momentum. We use the model of Callaway \cite{cal}, with one speed $v_0$. The collisions have rate $\gamma$, and a part $\rho\in[0,1)$ of them conserve the momentum:
$$\Omega f=\gamma\left(f-\left<f,1\right>-d\rho\left<f,c\right>c\right)$$
Here we used $\left<c,c\right>=1/d$. Thus $\rho\gamma$ is the rate of the normal collisions, and $(1-\rho)\gamma$ is the rate of the resistive ones. The free flight gives for $\Omega+iqv$ a continuous spectrum, corresponding to the segment $s\in-\gamma+iqv_0[-1,1]$, and the equation for the other modes goes back to \cite{gkd}, see also \cite{bgs}. With $\Lambda=v_0/\gamma$ being the mean free path, it is as follows:

\begin{proposition}
Let $g=1/(q\Lambda)$. The modes with $Re(s)>-\gamma$ are given by $s=qv_0(a-g)$, with $a$ being a solution with $Re(a)>0$ of the equation $D(a)=0$, where:
$$D(a)=1-gI+d\rho gJ(g-a)\quad,\quad J=1-aI$$
These solutions satisfy $Re(a)<g$ and $|Im(a)|<1$.
\end{proposition}

\begin{proof}
We look for $u$ with $(s+\Omega+iqv)u=0$, which reads $(a+ic)u=g\left<u,1\right>+d\rho g\left<u,c\right>c$. With $I_k=\left<c^k/(a+ic),1\right>$ we have $I_0=I$, then $I_1=-iJ$ and $I_2=aJ$, so the scalar products with $1$ and with $c$ give a system with matrix
$$\begin{pmatrix}1-gI&id\rho gJ\\ igJ&1-d\rho gaJ\end{pmatrix}$$
and the determinant is $(1-gI)(1-d\rho gaJ)+d\rho g^2J^2=1-gI+d\rho gJ(-a+gaI+gJ)$, with $aI+J=1$. Finally, by taking the scalar product with $u$, normalized by $||u||=1$, we obtain $a+i\left<cu,u\right>=g|\left<u,1\right>|^2+d\rho g|\left<u,c\right>|^2$. Since $1$ and $\sqrt{d}\,c$ are orthonormal, the right term is at most $g$, with equality only when $u$ is constant, which is not a solution, and we have $|\left<cu,u\right>|<1$.
\end{proof}

When crossing the continuous spectrum the function $I$ can be continued analytically, so that the equation has more solutions. These were studied too, and for instance the complex ones found in \cite{sjo} for $d=3$ and $\rho=0.1$ have $Re(s)<-\gamma$. They do not correspond to eigenvalues, and this is why we insist on the condition $Re(s)>-\gamma$.

For $d=3$ and $\rho=0$ the equation is $gI=1$, and we get $s=\gamma(q\Lambda\cot(q\Lambda)-1)$, for $q\Lambda<\pi/2$, see \cite{rom}. This is real, as we already know. At the other end, for $\rho=1$ and $q$ small, we have waves with speed $v_0/\sqrt{d}$, which is the usual second sound. In order to understand what happens in between, we study first the real solutions. We use the following functions, and numbers:
$$F=\frac{I}{J}\quad,\quad W=\frac{J}{I}=\frac{1}{I}-a\quad,\quad m=\frac{\sqrt{\pi}\,\Gamma(d/2)}{\Gamma((d-1)/2)}\quad,\quad\beta=m^2-d+2$$
For instance in dimension 2 we have $m=\beta=1$ and $F=\sqrt{1+a^2}+a$, $W=\sqrt{1+a^2}-a$, and in dimension 3 we have $m=\pi/2$ and $\beta=\pi^2/4-1$. These functions are elementary in any integer dimension, and for instance for $d=4$ we have $m=\beta=2$ and $I=2\sqrt{1+a^2}-2a$. In general, we have the following result:

\begin{proposition}
On the half-line $a>0$ we have $F',F''>0$ and $W''>0$, and $-1<W'<0$. When $a\to0$ we have $F\to m$ and $F'\to\beta$, with $\beta>0$ and $2\sqrt{\beta}>m$, and when $a\to\infty$ we have $F=da+O(1/a)$.
\end{proposition}

\begin{proof}
The results are clear for $d=2$, so assume $d>2$. By integrating the derivative of $(1-c^2)^{(d-1)/2}/(a+ic)$ we obtain the differential equation of $I$, and then those of $W$ and $F$:
$$(1+a^2)I'=(d-3)aI-(d-2)$$
$$(1+a^2)W'=(d-2)W^2+(d-1)aW-1\quad,\quad(1+a^2)F'=F^2-(d-1)aF-(d-2)$$
At $a\to0$ the function $I$ goes to $\pi$ times the density of $c$ at 0, which is $m$, and so $F\to m$ and $F'\to\beta$. Since $\ln\Gamma$ is strictly convex we have $\pi(d-2)/2<m^2<\pi(d-1)/2$, so $\beta>0$, and $4\beta-m^2=3m^2-4(d-2)>0$. At infinity the moments $\left<c^2,1\right>=1/d$ and $\left<c^4,1\right>=3/(d(d+2))$ give
$$F=da+\frac{2(d-1)}{(d+2)a}+O(a^{-3})$$
and we can differentiate such expansions. Thus the signs in the statement are the good ones for $a$ big, and in each case it is enough to look at what happens at the biggest zero.

At a zero of $W'$ we have $(1+a^2)W''=(d-1)W>0$, which is impossible at the biggest one, since $W'<0$ afterwards. So $W'<0$, and then $F'=-W'/W^2>0$. Also $W'=-I'/I^2-1>-1$, because $aI<1$ gives $I'<0$. At a zero of $W''$ we have $(1+a^2)W'''=2(d-2)W'(W'+1)<0$, which is impossible at the biggest one, so $W''>0$.

Regarding $F$, by the inequality of Jensen $J=\left<c^2/(a^2+c^2),1\right>$ is smaller than $1/(da^2+1)$, and so $F=(1/J-1)/a>da$. At a point where $F'=d$ we have $(1+a^2)F''=(d+1)(F-da)>0$, which is impossible at the biggest one, since $F'<d$ for $a$ big. Thus $F'<d$ everywhere. Finally, at a zero of $F''$ we have $(1+a^2)F'''=2F'(F'-d)<0$, which is impossible at the biggest one, so $F''>0$.
\end{proof}

We can now describe the real solutions, and this is where the critical wavelength appears:

\begin{theorem}
For any $d\geq2$ and $\rho\in[0,1)$ there is a number $g_*>0$ such that $D(a)=0$ has no solutions $a\geq0$ when $g<g_*$, and has such solutions when $g>g_*$, with the biggest one being simple, and nonzero. The function $\rho\to g_*$ is continuous and strictly increasing, from $1/m$ at $\rho=0$, to $\infty$ for $\rho\to1$, and we have
$$g_*=\frac{2}{m+\sqrt{m^2-4d\rho}}\quad\text{for}\quad\rho\leq\rho_0(d)=\frac{d-2}{d}\left(1+\frac{m}{\sqrt{\beta}}\right)^{-1}$$
while for $\rho>\rho_0(d)$ we have $g_*>1/\sqrt{\beta}$, and at $g=g_*$ there is a unique solution, which is double, and nonzero.
\end{theorem}

\begin{proof}
At $a=0$ we use the limits from the right. The solutions satisfy $a<g$, and for $0\leq a<g$ we have:
$$D=-(g-a)J\Psi\quad,\quad\Psi=F-\frac{1}{g-a}-d\rho g$$
Consider the functions $G=a+1/\sqrt{F'}$ and $R=(F-\sqrt{F'})/G$. We have $\Psi'>0$ precisely when $G(a)<g$. With $w=\sqrt{-W'}<1$ we have $G=a+W/w$, and by differentiating we obtain:
$$G'=1-w+\frac{WW''}{2w^3}>0\quad,\quad R'=\frac{G'}{G^2}\left(aF'-F+2\sqrt{F'}\right)>0$$
Indeed, the quantity between parentheses has derivative $aF''+F''/\sqrt{F'}>0$, and its value at 0 is $2\sqrt{\beta}-m>0$. So $G$ increases from $g_0=1/\sqrt{\beta}$ to $\infty$, and $R$ increases from $\sqrt{\beta}(m-\sqrt{\beta})$, which equals $d\rho_0(d)$, to $d$.

When $g\leq g_0$ the maximum of $\Psi/g$ on $[0,g)$ is attained at 0, and equals $m/g-1/g^2-d\rho$, which increases with $g$, because $g_0<2/m$. When $g>g_0$ it is attained at the point $a$ with $G(a)=g$, and equals $R(a)-d\rho$, which increases with $g$ too. Thus there is a unique $g_*$ where this maximum vanishes, and all the assertions follow. For $\rho\leq\rho_0(d)$ we must solve $d\rho g^2-mg+1=0$, and for $\rho>\rho_0(d)$ we have $g_*=G(a)$, with $a>0$ given by $R(a)=d\rho$. For $g>g_*$ the biggest solution is simple, because $\Psi'<0$ there, and it is nonzero, because $\Psi>0$ at the point where the maximum is attained. Finally, at $\Psi'=0$ we have $\Psi''=F''-2(F')^{3/2}=-2(F')^{3/2}G'<0$, so the solution at $g=g_*$ is double when $\rho>\rho_0(d)$.
\end{proof}

In other words, a usual diffusion, with a real mode which decays slower than the free flight, exists precisely when the wavelength is bigger than $2\pi\Lambda g_*$. In dimension 3 we have $\rho_0(3)=(\pi\sqrt{\pi^2-4}-\pi^2+4)/12=0.1451\ldots$ and for $\rho\leq\rho_0(3)$ this wavelength is $8\pi\Lambda/(\pi+\sqrt{\pi^2-48\rho})$.

\section{The threshold for waves}

We will see now that $\rho_0(d)$ is the threshold for the waves. When the wavelength varies, the modes which are not real can appear in 2 ways, namely from a double real mode, or from the continuous spectrum. This latter situation means that $D$ vanishes on the segment $(-i,i)$, where we use the limits from the right, and here the result is as follows:

\begin{proposition}
For $d>2$ the equation $D(iy)=0$ with $y\in(0,1)$ has solutions only when $\rho>\rho_0(d)$, and then only for one value of $y$, and for one value $g_1$ of $g$. When $\rho$ increases $y$ strictly increases, and $g_1$ strictly decreases, and we have $g_1<1/\sqrt{\beta}$. For $d=2$ and $\rho>0$ there are no solutions.
\end{proposition}

\begin{proof}
Let $x=y^2$. By the equation of $I$ in the proof of Proposition 8.3 we have $I=A-iyL$, with:
$$A=m(1-x)^{(d-3)/2}\quad,\quad L=(d-2)\int_0^1(1-x+xb^2)^{(d-4)/2}db$$
$$2x(1-x)L'=d-2-(1+(d-4)x)L$$
Here the derivative is with respect to $x$. We have $J=j-iyA$ with $j=1-xL$, and so:
$$Im\,D(iy)=gy\left(L-d\rho(j+gA)\right)$$
For $d=2$ we have $L=0$ and $j=1$, so this is nonzero. Assume now $d>2$. Then the vanishing of $D(iy)$ is equivalent, by plugging the value of $d\rho$ into the real part, and simplifying, to:
$$g^2=\frac{j}{A^2-Lj}\quad,\quad\frac{1}{d\rho}=\frac{j+gA}{L}$$
These equations give $j>0$, and since $2(1-x)j'=-L-(d-2)j$, the function $j$ decreases on the interval starting at $x=0$ where it is positive, and is negative afterwards. We have as well
$$L>\frac{d-2}{1+(d-2)x}$$
for $x>0$, because the 2 functions are equal at 0, the derivative of $L$ is bigger there, and at a first point where they are equal again the above equation would give a bigger derivative for $L$, the difference between its 2 sides, for the function on the right, being $2(d-2)(d-1)x/(1+(d-2)x)^2>0$.

Consider the functions $B=Lj/A^2$ and $C=j/L^2$. By using the above equations we obtain
$$2x(1-x)Lj(\ln B)'=d-2-(1+(d-2)x)L<0$$
so $B$ decreases, from $B(0)=(d-2)/m^2<1$. Also $C$ decreases. This is clear for $d\leq4$, when $L$ is increasing, or constant. For $d>4$ we have $L\leq d-2$, and:
$$-2x(1-x)Lj(\ln C)'=(d-2)j(1+j)+4j(1-j)+L(1-3j)\geq L(1-j)^2+4j(1-j)>0$$
Now in terms of $B,C$ the second equation is $1/(d\rho)=\sqrt{jC}+\sqrt{C/(1-B)}$, so $\rho$ strictly increases with $x$, from $\rho_0(d)$ at $x\to0$, where $j=1$ and $L=d-2$, to $\infty$ at $j\to0$.

It remains to prove that $g$ decreases, starting from $1/\sqrt{\beta}$. For $d\leq4$ this follows from $g^2=B/(L(1-B))$. For $d>4$ we have $g^{-2}=A^2/j-L$, with $L$ decreasing, and with
$$2(1-x)j\left(\ln\frac{A^2}{j}\right)'=L-(d-4)j=(1+(d-4)x)L-(d-4)>\frac{2}{1+(d-2)x}>0$$
by using the above estimate of $L$, and this gives the result.
\end{proof}

We can now formulate our main result about the waves, as follows:

\begin{theorem}
In dimension $d\geq2$ there is a wavelength having modes with $s$ not real, and $Re(s)>-\gamma$, precisely when:
$$\rho>\rho_0(d)=\frac{d-2}{d}\left(1+\frac{m}{\sqrt{m^2-d+2}}\right)^{-1}$$
In this case the values of $g=1/(q\Lambda)$ having this property form the interval $(g_1,g_*)$, with the convention $g_1=0$ for $d=2$, and there are then exactly $2$ modes with $Re(s)>-\gamma$, which are conjugate.
\end{theorem}

\begin{proof}
For $\rho=0$ there are no such modes, by Theorem 8.1. Assume $\rho>0$, and let $N(g)$ be the number of zeros of $D$ with $Re(a)>0$, counted with multiplicities.

{\em Step 1.} Let us first see what happens outside the segment $(-i,i)$. We have $J\neq0$ for $Re(a)>0$, because $J=\left<c^2/(a^2+c^2),1\right>$ is positive for $a$ real, and has nonzero imaginary part otherwise. At $a=iy$ with $y\geq1$ either $I$ is infinite, and then $y=1$, and $D$ is infinite as well, because the coefficient of $I$ is $-g(1+d\rho+id\rho g)\neq0$, or $I=-ib$ with $b>0$, and then $J=1-yb<0$, and $Im\,D(iy)=g(b-d\rho yJ)>0$. So, there are no zeros there, and since $D\to1$ at infinity, $N(g)$ changes only when a zero crosses $(-i,i)$.

{\em Step 2.} For $g$ big we have $N(g)=2$, with both zeros real. Indeed, the zeros cannot stay bounded when $g\to\infty$, since they would converge, on a subsequence, to a point with $J=0$, and the only points where this could happen are on $[-i,i]$. But on $(-i,i)$ we have $J=j-iyA\neq0$, and at $\pm i$ we have $J\neq0$ by Step 1. Thus $a\to\infty$, and with $z=a/g$ the equation $D=0$, which reads $F=d\rho g+1/(g-a)$, becomes
$$(1-z)\left(\frac{F(gz)}{g}-d\rho\right)=\frac{1}{g^2}$$
with the left side converging to $(1-z)(dz-d\rho)$, uniformly around each $z$ in the right half-plane. So, for $g$ big there is exactly one zero with $z$ close to 1, and one with $z$ close to $\rho$, which are real, by conjugation. There are no others, because $Re(z)<1$ and $|Im(z)|<1/g$, and $z\to0$ is excluded, since $F(a)/g\simeq dz$ for $a$ big.

{\em Step 3.} When $d>2$ and $\rho>\rho_0(d)$, a pair of zeros enters at $\pm iy$ when $g$ increases through $g_1$. Indeed, let us view the complex numbers as vectors in $\mathbb R^2$, and let $r=d\rho$. At the point in Proposition 9.1 both the derivative of $Im\,D$ with respect to $r$, and the derivative with respect to $g$ of the real part, when $r$ is eliminated by using $Im\,D=0$, which is $(j-g^2(A^2-Lj))/(j+gA)$, are negative, so $\det(D_g,D_r)>0$. By differentiating $D=0$ along the curve in Proposition 9.1, parametrized by $y$, we obtain
$$\det(-D_g,D_y)=\det(D_g,D_r)\,\frac{dr}{dy}>0$$
and since $D_y=iD_a$, this gives $D_a\neq0$, and $Re(da/dg)=\det(-D_g,D_y)/|D_a|^2>0$.

{\em Step 4.} We let now $g$ decrease from $\infty$, with $\rho\neq\rho_0(d)$. The number of zeros which are not real can change only at a double real zero, or at a crossing of $(-i,i)$ away from 0. At $a=0$ we have $\Psi=\Psi'=0$ only when $g=1/\sqrt{\beta}$ and $\rho=\rho_0(d)$, so a double zero does not appear there.

If $\rho<\rho_0(d)$ there are no double real zeros, by Theorem 8.4, and no crossings, by Proposition 9.1, so all the zeros are real, for any $g$. For $\rho=\rho_0(d)$ the same holds, because a zero which is not real would persist for the nearby values of $\rho$.

If $\rho>\rho_0(d)$ we have $g_1<1/\sqrt{\beta}<g_*$, and for $g>g_*$ all the zeros are real. At $g_*$ there is a double real zero, and for $g<g_*$ there are no real zeros, so the 2 zeros become conjugate, and $N(g)=2$ for $g$ slightly smaller than $g_*$. This remains true for any $g\in(g_1,g_*)$, and at $g_1$ the 2 zeros leave, by Step 3, so that $N(g)=0$ for $g<g_1$.
\end{proof}

Here are some values of the threshold, which goes to $\sqrt{\pi-2}/(\sqrt{\pi-2}+\sqrt{\pi})$ for $d\to\infty$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$d$&2&3&4&5&10&$\infty$\\
\hline
$\rho_0(d)$&0&0.1451&0.2071&0.2424&0.3104&0.3761\\
\hline
\end{tabular}
\end{center}

The explanation is in the free flight. In dimension 1 all the phonons move along the grating, and there are always waves, because the equation is $s^2+(1-\rho)\gamma s+q^2v_0^2=0$. In dimension 2 the law of $c$ is still concentrated close to $\pm1$, and a small part of normal collisions is enough for transforming this into a collective motion. In dimension 3 the law of $c$ is uniform, the free flight mixes the phases in a more efficient way, and the normal collisions must win against this. In terms of the rates of the 2 types of collisions, the condition in dimension 3 is that the normal one is bigger than 0.1698 times the resistive one. This is much weaker than what is usually required \cite{gkd}, \cite{gkr}, but the waves which appear close to the threshold are strongly damped.

Here are the corresponding values of $q\Lambda=1/g$, both endpoints being excluded, and for $d=3$ the best ratio between the frequency and the damping, found by {\tt waves.py}:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
$\rho$&0.01&0.1&0.15&0.2&0.3&0.5&0.7&0.9\\
\hline
$d=2$, $q\Lambda$ from&0.980&0.829&0.759&0.695&0.581&0.388&0.222&0.072\\
\hline
$d=3$, $q\Lambda$ from&--&--&1.194&1.043&0.819&0.510&0.281&0.089\\
\hline
$d=3$, $q\Lambda$ to&--&--&1.236&1.480&1.924&2.722&3.465&4.180\\
\hline
best $|Im(s)|/|Re(s)|$&--&--&0.21&0.71&1.24&2.03&2.70&3.66\\
\hline
\end{tabular}
\end{center}

Some of these values were known, as solutions of the equation in Proposition 8.2. For $d=3$ and $\rho=0.2$ and $0.3$ they appear in \cite{sjo}, and for $d=2$ and $\rho=0.5$ see \cite{bgs}. Here is the picture of the region where the waves exist, whose corner in dimension 3 is at the threshold:

\begin{center}
\begin{tikzpicture}[xscale=6,yscale=.9]
\fill[magenta!18] plot coordinates {(0.145,1.211)(0.146,1.214)(0.146,1.215)(0.146,1.216)(0.146,1.218)(0.147,1.220)(0.147,1.223)(0.148,1.226)(0.149,1.229)(0.149,1.232)(0.150,1.236)(0.151,1.240)(0.152,1.245)(0.153,1.249)(0.154,1.255)(0.155,1.260)(0.156,1.266)(0.157,1.273)(0.159,1.279)(0.160,1.287)(0.162,1.294)(0.163,1.303)(0.165,1.311)(0.167,1.321)(0.169,1.331)(0.171,1.341)(0.173,1.352)(0.176,1.364)(0.178,1.377)(0.181,1.390)(0.184,1.404)(0.187,1.420)(0.191,1.436)(0.194,1.453)(0.198,1.471)(0.202,1.491)(0.207,1.511)(0.212,1.534)(0.217,1.558)(0.222,1.583)(0.228,1.611)(0.235,1.641)(0.242,1.674)(0.250,1.709)(0.259,1.747)(0.269,1.789)(0.279,1.835)(0.291,1.886)(0.304,1.942)(0.319,2.005)(0.336,2.076)(0.356,2.157)(0.379,2.249)(0.406,2.357)(0.438,2.483)(0.477,2.636)(0.527,2.823)(0.590,3.062)(0.676,3.378)(0.800,3.826)(1.000,4.531)} -- plot coordinates {(1.000,0.000)(0.970,0.026)(0.900,0.089)(0.800,0.182)(0.700,0.281)(0.600,0.389)(0.500,0.510)(0.400,0.649)(0.300,0.818)(0.250,0.921)(0.200,1.043)(0.180,1.099)(0.160,1.161)(0.150,1.194)(0.147,1.205)(0.145,1.211)} -- cycle;
\draw[->] (0,0)--(1.06,0) node[right]{\small $\rho$};
\draw[->] (0,0)--(0,4.9) node[above]{\small $q\Lambda$};
\foreach \x in {0.2,0.4,0.6,0.8,1} \draw (\x,.06)--(\x,-.06) node[below]{\small \x};
\foreach \y in {1,2,3,4} \draw (.008,\y)--(-.008,\y) node[left]{\small \y};
\draw[blue,thick] plot coordinates {(0.145,1.211)(0.146,1.214)(0.146,1.215)(0.146,1.216)(0.146,1.218)(0.147,1.220)(0.147,1.223)(0.148,1.226)(0.149,1.229)(0.149,1.232)(0.150,1.236)(0.151,1.240)(0.152,1.245)(0.153,1.249)(0.154,1.255)(0.155,1.260)(0.156,1.266)(0.157,1.273)(0.159,1.279)(0.160,1.287)(0.162,1.294)(0.163,1.303)(0.165,1.311)(0.167,1.321)(0.169,1.331)(0.171,1.341)(0.173,1.352)(0.176,1.364)(0.178,1.377)(0.181,1.390)(0.184,1.404)(0.187,1.420)(0.191,1.436)(0.194,1.453)(0.198,1.471)(0.202,1.491)(0.207,1.511)(0.212,1.534)(0.217,1.558)(0.222,1.583)(0.228,1.611)(0.235,1.641)(0.242,1.674)(0.250,1.709)(0.259,1.747)(0.269,1.789)(0.279,1.835)(0.291,1.886)(0.304,1.942)(0.319,2.005)(0.336,2.076)(0.356,2.157)(0.379,2.249)(0.406,2.357)(0.438,2.483)(0.477,2.636)(0.527,2.823)(0.590,3.062)(0.676,3.378)(0.800,3.826)(1.000,4.531)};
\draw[magenta,very thick] plot coordinates {(0.145,1.211)(0.147,1.205)(0.150,1.194)(0.160,1.161)(0.180,1.099)(0.200,1.043)(0.250,0.921)(0.300,0.818)(0.400,0.649)(0.500,0.510)(0.600,0.389)(0.700,0.281)(0.800,0.182)(0.900,0.089)(0.970,0.026)(1.000,0.000)};
\draw[brown,thick] plot coordinates {(0.000,1.000)(0.020,0.961)(0.040,0.926)(0.060,0.892)(0.080,0.860)(0.100,0.829)(0.120,0.800)(0.140,0.773)(0.160,0.746)(0.180,0.720)(0.200,0.695)(0.220,0.671)(0.240,0.647)(0.260,0.625)(0.280,0.603)(0.300,0.581)(0.320,0.560)(0.340,0.539)(0.360,0.519)(0.380,0.499)(0.400,0.480)(0.420,0.461)(0.440,0.442)(0.460,0.424)(0.480,0.406)(0.500,0.388)(0.520,0.371)(0.540,0.353)(0.560,0.336)(0.580,0.319)(0.600,0.303)(0.620,0.286)(0.640,0.270)(0.660,0.254)(0.680,0.238)(0.700,0.222)(0.720,0.207)(0.740,0.191)(0.760,0.176)(0.780,0.161)(0.800,0.146)(0.820,0.131)(0.840,0.116)(0.860,0.101)(0.880,0.086)(0.900,0.072)(0.920,0.057)(0.940,0.043)(0.960,0.028)(1.000,0.000)};
\fill (.1451,1.2114) circle(.008 and .053);
\node at (.7,1.9){\small waves, $d=3$};
\node at (.3,3.4){\small free flight};
\node[brown] at (.2,.32){\small $d=2$};
\end{tikzpicture}

\smallskip

{\footnotesize The region with waves. In dimension 3 it starts at $\rho=0.1451$, and in dimension 2 it is above the brown curve.}
\end{center}

Below this region there is a real mode, as for the diffusion. Above it there is only the free flight, which gives oscillations too, but of a different type, damped as $e^{-\gamma t}$. So, the waves should be searched at wavelengths which are a few times the mean free path. In dimension 2 they exist at all the small wavelengths, but their damping is then close to the one of the free flight.

A more demanding question is whether the oscillation is at least as fast as its damping, and here the answer is again sharp:

\begin{theorem}
In the model of Callaway, in dimension $3$, there is a wavelength having a mode with $Re(s)>-\gamma$ and $|Im(s)|\geq|Re(s)|$ if and only if
$$\rho>\frac{t}{3y(1-yt+\pi y/2)}=0.25009\ldots$$
where $t={\rm artanh}(y)$, and $y=0.58547\ldots$ is the solution in $(0,1)$ of $y^2(\pi^2/4+t^2)=1$.
\end{theorem}

\begin{proof}
Let $a=x+iy$, with $x,y>0$, be the solution giving the mode with $Im(s)>0$, for $g\in(g_1,g_*)$. We have $s=qv_0(a-g)$, so we are interested in the quotient $Q=y/(g-x)$. At $g=g_1$ this is $y/g_1$, for the point $iy$ on the axis, and at $g_*$ it is 0. By Proposition 9.1, $y$ increases with $\rho$, and $g_1$ decreases, so $y/g_1$ increases. In dimension 3 we have $A=\pi/2$ and $L=t/y$, so this equals 1 when $y^2(\pi^2/4-(t/y)j)=j$ with $j=1-yt$, which means $y^2(\pi^2/4+t^2)=1$, and the corresponding value of $\rho$, that we denote by $\rho_*$, is the one in the statement. So, when $\rho>\rho_*$ we have $Q>1$ for $g$ close to $g_1$. It remains to prove that for $\rho\leq\rho_*$ we have $Q<1$, and it is enough to show that, when $g$ increases, $Q$ can cross 1 only by decreasing. This includes the case $\rho=\rho_*$, where $Q=1$ at the endpoint $g_1$, which is excluded, because the computations below extend by continuity to this endpoint.

{\em Step 1.} The equation $D=0$ reads $F=3\rho g+1/z$ with $z=g-a$. At a point with $Q=1$ we have $z=(1-i)y$ and $Im(F)=1/(2y)$. Let us write $F'=M+iN$ at this point, and $T=1/(2y^2)$, $r=3\rho$. By differentiating with respect to $g$ we obtain $z'=(F'-r)/(F'-iT)$, and since $Q=-Im(z)/Re(z)$, we obtain:
$$-y\,|F'-iT|^2\,\frac{dQ}{dg}=M^2+N^2+(T-r)(M-N)-rT$$
We will prove that we have $N>0$, $M>1.2$ and $1\leq T\leq3$. Then the above quantity is at least $1.44+1.2(T-r)-(T-r)^2/4-rT$, which decreases with $r$, and is concave in $T$. For $r=0.751$, which is bigger than $3\rho_*$, its values at $T=1$ and $T=3$ are $0.97$ and $0.62$, so it is positive, as desired.

{\em Step 2.} On the axis, at $a=ib$ with $0<b<1$, we have $Re(F)=\pi p(b^2)/2$, where:
$$p(u)=\frac{1}{\Delta(u)}\quad,\quad\Delta(u)=(1-\sqrt{u}\,{\rm artanh}\sqrt{u})^2+\frac{\pi^2u}{4}$$
For $|b|>1$ we have $Re(F)=0$. We claim that $p$ is decreasing and concave on $(0,1)$. We have $\Delta(-a^2)=J(1+a(\pi-I))$, which does not vanish for $Re(a)>0$, because $J\neq0$ and $Re(1/a+\pi-I)>0$. Thus $p$ is analytic outside $[1,\infty)$, and it is of order $\sqrt{|u|}$ at infinity. On the upper side of the cut, $\sqrt{u}\,{\rm artanh}\sqrt{u}$ has real part bigger than 1, and positive imaginary part, and this gives $Im(\Delta)>0$ and $Im(p)<0$. So, by the formula of Cauchy
$$p(u)=1+\frac{u}{\pi}\int_1^\infty\frac{Im\,p(x+i0)}{x(x-u)}\,dx$$
and by differentiating we obtain $p'<0$ and $p''<0$, as claimed.

{\em Step 3.} The function $F-3a$ goes to 0 at infinity, and $Re(F)$ is $3x$ plus the Poisson integral of its boundary values. Let $K(w)=x/(\pi(x^2+w^2))$ and $H(b)=-\pi bp'(b^2)$, which is positive, with $H(b)/b$ increasing. By integrating by parts, with $p(1)=0$, we obtain:
$$N=-\frac{\partial Re(F)}{\partial y}=\int_0^1H(b)\left(K(y-b)-K(y+b)\right)db>0$$
Thus $Im(F)$ increases with $x$, from its value on the axis to $3y$. At a point with $Q=1$ we have $Im(F)=1/(2y)$, so $y^2\geq1/6$, and the inequality on the axis gives $2y(\pi^2y/4-jt)\leq\Delta(y^2)$, which after simplification is $y^2(\pi^2/4+t^2)\leq1$, and so $y\leq0.5855$. Thus we have $1\leq T\leq3$.

{\em Step 4.} For $0<y\leq0.6$ we have, since $H(b)/b$ is increasing, and $K'(y-b)$ has the sign of $b-y$:
$$\frac{\partial M}{\partial x}=\frac{\partial N}{\partial y}\geq\int_0^1H(b)K'(y-b)db\geq\frac{H(y)}{y}\left(\int_0^1K(y-b)db-K(1-y)\right)\geq0$$
Here we used at the end the convexity of $1/(x^2+w)$, and the fact that the average of $(y-b)^2$ over $b\in[0,1]$ is smaller than $(1-y)^2$. So, $M$ is bigger than its value on the axis. From $F'=(F-a)^2/(1+a^2)-1$ we obtain this value, with $u=y^2\leq0.36$:
$$M(0,y)=\frac{\pi^2/4-(\pi^2y/4-jt-y\Delta)^2}{(1-u)\Delta^2}-1$$
By using $1-u-u^2/(3(1-u))\leq j\leq1-u-u^2/3$ we have $1+0.467u\leq\Delta\leq1+0.468u+0.59u^2$, and this gives $(1-u)\Delta^2\leq1$, and $0\leq\pi^2y/4-jt-y\Delta\leq0.44$. Thus $M\geq\pi^2/4-0.44^2-1>1.2$.
\end{proof}

When the 2 numbers are equal, after one period only $e^{-2\pi}=0.2\%$ of the amplitude is left. So, even for $\rho>0.25$ such waves are hard to see, and we will look now for a better test.

\section{The sign of the amplitude}

We discuss here what can be seen directly, namely the amplitude $T(q,t)$ of a grating of wavelength $\lambda=2\pi/q$. This is a real function, with $T(q,0)=1$. Here is what it looks like, in dimension 3:

\begin{center}
\begin{tikzpicture}[xscale=1.05,yscale=1.7]
\draw[->] (0,0)--(8.4,0) node[right]{\small $\gamma t$};
\draw[->] (0,-.4)--(0,1.15);
\foreach \x in {2,4,6,8} \draw (\x,.03)--(\x,-.03) node[below]{\small \x};
\foreach \y in {0,1} \draw (.04,\y)--(-.04,\y) node[left]{\small \y};
\draw[blue,thick] plot coordinates {(0.000,1.000)(0.100,0.997)(0.200,0.990)(0.300,0.979)(0.400,0.964)(0.500,0.946)(0.600,0.924)(0.700,0.901)(0.800,0.876)(0.900,0.849)(1.000,0.821)(1.100,0.792)(1.200,0.762)(1.300,0.732)(1.400,0.702)(1.500,0.672)(1.600,0.642)(1.700,0.613)(1.800,0.584)(1.900,0.556)(2.000,0.528)(2.100,0.502)(2.200,0.476)(2.300,0.451)(2.400,0.427)(2.500,0.404)(2.600,0.382)(2.700,0.361)(2.800,0.341)(2.900,0.322)(3.000,0.304)(3.100,0.287)(3.200,0.271)(3.300,0.255)(3.400,0.241)(3.500,0.227)(3.600,0.214)(3.700,0.201)(3.800,0.190)(3.900,0.179)(4.000,0.169)(4.100,0.159)(4.200,0.150)(4.300,0.141)(4.400,0.133)(4.500,0.125)(4.600,0.118)(4.700,0.111)(4.800,0.105)(4.900,0.099)(5.000,0.093)(5.100,0.088)(5.200,0.083)(5.300,0.078)(5.400,0.074)(5.500,0.069)(5.600,0.066)(5.700,0.062)(5.800,0.058)(5.900,0.055)(6.000,0.052)(6.100,0.049)(6.200,0.046)(6.300,0.044)(6.400,0.041)(6.500,0.039)(6.600,0.037)(6.700,0.034)(6.800,0.033)(6.900,0.031)(7.000,0.029)(7.100,0.027)(7.200,0.026)(7.300,0.024)(7.400,0.023)(7.500,0.022)(7.600,0.020)(7.700,0.019)(7.800,0.018)(7.900,0.017)(8.000,0.016)};
\draw[brown,thick] plot coordinates {(0.000,1.000)(0.100,0.997)(0.200,0.990)(0.300,0.978)(0.400,0.961)(0.500,0.941)(0.600,0.917)(0.700,0.890)(0.800,0.860)(0.900,0.828)(1.000,0.793)(1.100,0.757)(1.200,0.719)(1.300,0.680)(1.400,0.641)(1.500,0.601)(1.600,0.560)(1.700,0.520)(1.800,0.481)(1.900,0.441)(2.000,0.403)(2.100,0.365)(2.200,0.329)(2.300,0.294)(2.400,0.260)(2.500,0.228)(2.600,0.197)(2.700,0.168)(2.800,0.140)(2.900,0.114)(3.000,0.090)(3.100,0.068)(3.200,0.047)(3.300,0.028)(3.400,0.010)(3.500,-0.005)(3.600,-0.020)(3.700,-0.032)(3.800,-0.044)(3.900,-0.053)(4.000,-0.062)(4.100,-0.069)(4.200,-0.075)(4.300,-0.080)(4.400,-0.084)(4.500,-0.087)(4.600,-0.089)(4.700,-0.090)(4.800,-0.090)(4.900,-0.090)(5.000,-0.089)(5.100,-0.088)(5.200,-0.086)(5.300,-0.084)(5.400,-0.081)(5.500,-0.078)(5.600,-0.075)(5.700,-0.071)(5.800,-0.067)(5.900,-0.064)(6.000,-0.060)(6.100,-0.056)(6.200,-0.052)(6.300,-0.048)(6.400,-0.044)(6.500,-0.040)(6.600,-0.036)(6.700,-0.033)(6.800,-0.029)(6.900,-0.026)(7.000,-0.023)(7.100,-0.020)(7.200,-0.017)(7.300,-0.014)(7.400,-0.011)(7.500,-0.009)(7.600,-0.007)(7.700,-0.005)(7.800,-0.003)(7.900,-0.001)(8.000,0.001)};
\draw[magenta,very thick] plot coordinates {(0.000,1.000)(0.100,0.997)(0.200,0.990)(0.300,0.977)(0.400,0.959)(0.500,0.937)(0.600,0.911)(0.700,0.880)(0.800,0.845)(0.900,0.807)(1.000,0.766)(1.100,0.721)(1.200,0.674)(1.300,0.626)(1.400,0.575)(1.500,0.523)(1.600,0.470)(1.700,0.416)(1.800,0.362)(1.900,0.308)(2.000,0.254)(2.100,0.201)(2.200,0.149)(2.300,0.098)(2.400,0.049)(2.500,0.002)(2.600,-0.043)(2.700,-0.086)(2.800,-0.127)(2.900,-0.165)(3.000,-0.200)(3.100,-0.233)(3.200,-0.263)(3.300,-0.289)(3.400,-0.313)(3.500,-0.334)(3.600,-0.351)(3.700,-0.366)(3.800,-0.377)(3.900,-0.386)(4.000,-0.391)(4.100,-0.394)(4.200,-0.394)(4.300,-0.392)(4.400,-0.387)(4.500,-0.380)(4.600,-0.371)(4.700,-0.359)(4.800,-0.346)(4.900,-0.331)(5.000,-0.315)(5.100,-0.297)(5.200,-0.278)(5.300,-0.259)(5.400,-0.238)(5.500,-0.217)(5.600,-0.195)(5.700,-0.173)(5.800,-0.150)(5.900,-0.128)(6.000,-0.106)(6.100,-0.084)(6.200,-0.062)(6.300,-0.041)(6.400,-0.021)(6.500,-0.001)(6.600,0.018)(6.700,0.036)(6.800,0.053)(6.900,0.068)(7.000,0.083)(7.100,0.097)(7.200,0.109)(7.300,0.120)(7.400,0.130)(7.500,0.138)(7.600,0.145)(7.700,0.151)(7.800,0.156)(7.900,0.160)(8.000,0.162)};
\node[blue] at (4.1,.38){\small $\rho=0$};
\node[brown] at (4.75,-.2){\small 0.5};
\node[magenta] at (2.55,-.25){\small 0.9};
\end{tikzpicture}

\smallskip

{\footnotesize Amplitude of a grating with $q\Lambda=1.25$, in dimension 3, as function of time, for 3 values of $\rho$.}
\end{center}

Negative amplitudes appear in experiments with graphite \cite{dea}, \cite{hea}, and they are the usual sign of second sound. However, as explained in \cite{zhw}, they appear as well when the phonons fly freely, where the amplitude is $J_0(qv_0t)$ in dimension 2, and $\sin(qv_0t)/(qv_0t)$ in dimension 3. So, we must find the wavelengths for which a negative amplitude means something. By using the number $g_*$ in Theorem 8.4, we have the following answer:

\begin{theorem}
In the model of Callaway, in dimension $d\geq2$ and with $\rho\in[0,1)$, consider the critical wavelength $\lambda(\rho)=2\pi\Lambda g_*$.
\begin{enumerate}
\item If $\lambda\geq\lambda(\rho)$ we have $T(q,t)\geq e^{-\gamma t}$, for any $t\geq0$.

\item If $\lambda<\lambda(\rho)$ then $T(q,t)$ changes its sign infinitely many times.
\end{enumerate}
\end{theorem}

\begin{proof}
We take $1/(qv_0)$ as unit of time, and we set $R(t)=e^{gt}T(q,t)$, with $g=1/(q\Lambda)$, so that we must compare $R$ with 1. By solving the system in the proof of Proposition 8.2, now with a source, the Laplace transform of $R$ is:
$$K(a)=\int_0^\infty e^{-at}R(t)dt=\frac{I-rgJ}{D}\quad,\quad r=d\rho$$
Since $D=(a-g)(I-rgJ)+J$, and $J\neq0$ for $Re(a)>0$, the numerator does not vanish at the zeros of $D$, and in terms of the function $W=J/I$ we have:
$$\frac{1}{K}=a-g+\Phi(W)\quad,\quad\Phi(x)=\frac{x}{1-rgx}$$

(1) Assume $g>g_*$, and let $a_0>0$ be the biggest real zero of $D$. By Theorem 9.2 all the other zeros are real too, so they are smaller, and $a_0$ is the singularity of $K$ having the biggest real part. We will prove that on the line $Re(a)=a_0$ we have $Re(K)\leq0$. Since $\Phi(W(a_0))=g-a_0>0$, we have $rgW(a_0)<1$. Assume for a moment that we have
$$Re\,W(a_0+iy)\leq W(a_0)$$
for any $y$. The function $\Phi$ is increasing on $(-\infty,1/(rg))$, and satisfies there $Re\,\Phi(x+iy)\leq\Phi(x)$, because $Re(1/z)\leq1/Re(z)$ when $Re(z)>0$. Thus with $a=a_0+iy$ we obtain
$$Re\left(\frac{1}{K}\right)\leq a_0-g+\Phi(Re\,W(a))\leq a_0-g+\Phi(W(a_0))=0$$
and so $Re(K)\leq0$, for $y\neq0$, as desired. Now let $C$ be the residue of $K$ at $a_0$. The function $e^{-a_0t}R(t)-C$ decays exponentially, and the real part of its Laplace transform at $iy$ is $Re\,K(a_0+iy)$, which is $O(1/y^2)$. By inverting this cosine transform, and by subtracting the value at $t=0$, which is $1-C$, we obtain:
$$e^{-a_0t}R(t)-1=\frac{2}{\pi}\int_0^\infty Re\,K(a_0+iy)\left(\cos(yt)-1\right)dy\geq0$$
Thus $R(t)\geq e^{a_0t}\geq1$, and for $g=g_*$ we obtain $R(t)\geq1$ by continuity.

It remains to prove the above inequality for $W$. This function is analytic and bounded for $Re(a)>0$, and goes to 0 at infinity, so $Re\,W$ is the Poisson integral of its boundary values. With $I(iy)=A-iY$ for $|y|<1$, where $Y=yL$ is as in Proposition 9.1, and with $I(iy)$ being imaginary for $|y|>1$, these boundary values are
$$Re\,W(iy)=\frac{1}{H(y)}\quad,\quad H=\frac{A^2+Y^2}{A}$$
for $|y|<1$, and 0 for $|y|>1$. We claim that $H$ increases on $(0,1)$. Once this is proved, the boundary values are even, and decreasing in $|y|$, and since the Poisson kernel has the same property, their convolution has its maximum at 0, which gives the result.

In dimension 2 we have $H=A=(1-y^2)^{-1/2}$, and the claim is clear. For $d>2$ the equation of $I$ gives:
$$(1-y^2)H'=y\left(S-(d-3)H\right)\quad,\quad S=\frac{2(d-2)Y}{yA}\quad,\quad\left(\frac{Y}{A}\right)'=\frac{d-2}{m}\,(1-y^2)^{-(d-1)/2}$$
This latter function is increasing, so $S$ is increasing too. For $d\leq3$ we are done. For $d>3$ the function $P=S-(d-3)H$ satisfies $(1-y^2)P'+(d-3)yP=(1-y^2)S'\geq0$, so $P$ multiplied by $(1-y^2)^{-(d-3)/2}$ is increasing, and it is enough to look at 0. Here we have $P(0)=2(d-2)^2/m-(d-3)m>0$, because $m^2<\pi(d-1)/2$, as seen in the proof of Proposition 8.3. This proves the claim.

(2) Assume $g<g_*$. If $R$ had a constant sign for $t$ big, then by a well-known theorem of Landau \cite{wid} its transform $K$ would be singular at the real point of the line bounding its half-plane of convergence. But $K$ is analytic at any point of $[0,\infty)$, by Theorem 8.4, so it would be analytic on a half-plane $Re(a)>-\varepsilon$. On the other hand $K$ is a fractional linear function of $I$, namely
$$K=\frac{(1+rga)I-rg}{1+rg(g-a)-g(1+ra(g-a))I}$$
with determinant 1, so $I$ would be meromorphic around $i$. This is impossible, because $I$ has a jump $2A\neq0$ when crossing the segment $(-i,i)$, arbitrarily close to $i$. This contradiction proves the result.
\end{proof}

Here $e^{-\gamma t}$ is the part of the phonons which have not collided yet. By Theorem 8.4 the function $\lambda(\rho)$ is continuous, strictly increasing, and goes to $\infty$ for $\rho\to1$. At $\rho=0$ we have $\lambda(0)=2\pi\Lambda/m$, which is $2\pi\Lambda$ in dimension 2, and $4\Lambda$ in dimension 3, the latter number being known as the wavelength where the real mode disappears \cite{rom}. Here are some values, computed by {\tt dimension.py} and {\tt sign.py}:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
$\rho$&0&0.05&0.1&0.1451&0.2&0.3&0.5&0.7&0.9\\
\hline
$\lambda(\rho)/\Lambda$, $d=2$&6.28&6.92&7.58&8.21&9.04&10.8&16.2&28.3&87.7\\
\hline
$\lambda(\rho)/\Lambda$, $d=3$&4&4.28&4.66&5.19&6.02&7.68&12.3&22.4&71.0\\
\hline
\end{tabular}
\end{center}

Thus, for a gas of this type, if $\Lambda$ is known then the critical wavelength determines $\rho$. Observe that in dimension 3 and for $\rho\leq\rho_0(3)$ the changes of sign appear in the absence of waves, and come from the free flight. So, a change of sign does not prove that there are waves, but when it appears at $\lambda\geq4\Lambda$ it proves that some of the collisions conserve the momentum. Here is the picture of the critical wavelengths:

\begin{center}
\begin{tikzpicture}[xscale=9,yscale=.2]
\fill[magenta!12] (0,0) -- plot coordinates {(0.000,4.000)(0.008,4.038)(0.015,4.077)(0.023,4.118)(0.031,4.161)(0.038,4.205)(0.046,4.252)(0.053,4.301)(0.061,4.352)(0.069,4.406)(0.076,4.462)(0.084,4.522)(0.092,4.586)(0.099,4.654)(0.107,4.726)(0.115,4.804)(0.122,4.887)(0.130,4.978)(0.137,5.077)(0.145,5.187)(0.150,5.261)(0.170,5.563)(0.200,6.022)(0.250,6.819)(0.300,7.677)(0.350,8.621)(0.400,9.684)(0.450,10.902)(0.500,12.331)(0.550,14.043)(0.600,16.150)(0.650,18.826)(0.700,22.360)} -- (.7,0) -- cycle;
\draw[->] (0,0)--(1.05,0) node[right]{\small $\rho$};
\draw[->] (0,0)--(0,24) node[above]{\small $\lambda/\Lambda$};
\foreach \x in {0.2,0.4,0.6,0.8,1} \draw (\x,.35)--(\x,-.35) node[below]{\small \x};
\foreach \y in {4,10,20} \draw (.007,\y)--(-.007,\y) node[left]{\small \y};
\draw[magenta,very thick] plot coordinates {(0.000,4.000)(0.008,4.038)(0.015,4.077)(0.023,4.118)(0.031,4.161)(0.038,4.205)(0.046,4.252)(0.053,4.301)(0.061,4.352)(0.069,4.406)(0.076,4.462)(0.084,4.522)(0.092,4.586)(0.099,4.654)(0.107,4.726)(0.115,4.804)(0.122,4.887)(0.130,4.978)(0.137,5.077)(0.145,5.187)(0.150,5.261)(0.170,5.563)(0.200,6.022)(0.250,6.819)(0.300,7.677)(0.350,8.621)(0.400,9.684)(0.450,10.902)(0.500,12.331)(0.550,14.043)(0.600,16.150)(0.650,18.826)(0.700,22.360)};
\draw[brown,thick] plot coordinates {(0.000,6.283)(0.025,6.598)(0.050,6.917)(0.075,7.242)(0.100,7.576)(0.125,7.921)(0.150,8.278)(0.175,8.651)(0.200,9.040)(0.225,9.449)(0.250,9.879)(0.275,10.333)(0.300,10.815)(0.325,11.327)(0.350,11.874)(0.375,12.460)(0.400,13.090)(0.425,13.770)(0.450,14.507)(0.475,15.310)(0.500,16.188)(0.525,17.155)(0.550,18.225)(0.575,19.415)(0.600,20.751)(0.620,21.942)(0.635,22.919)};
\draw[dashed] (.1451,0)--(.1451,5.19);
\fill (.1451,5.19) circle(.007 and .315);
\node at (.25,16){\small positive amplitude};
\node at (.5,4.5){\small changes of sign};
\node[brown] at (.47,18.3){\small $d=2$};
\node[magenta] at (.76,21){\small $d=3$};
\end{tikzpicture}

\smallskip

{\footnotesize The critical wavelength $\lambda(\rho)$, starting at $4\Lambda$ in dimension 3, where the waves appear at the point.}
\end{center}

In practice the amplitude must be negative in a visible way, and this happens only well below the critical wavelength. Here are the most negative values of $T(q,t)$, in dimension 3, found by {\tt sign.py} on the interval $0\leq\gamma t\leq20$, with 0 meaning that there are no such values:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$q\Lambda$&1&1.5&2&3&5\\
\hline
$\lambda/\Lambda$&6.28&4.19&3.14&2.09&1.26\\
\hline
$\rho=0$&0&0&$-0.0001$&$-0.037$&$-0.093$\\
\hline
$\rho=0.3$&$-0.002$&$-0.035$&$-0.067$&$-0.109$&$-0.148$\\
\hline
$\rho=0.5$&$-0.060$&$-0.112$&$-0.140$&$-0.168$&$-0.189$\\
\hline
$\rho=0.9$&$-0.409$&$-0.380$&$-0.353$&$-0.318$&$-0.283$\\
\hline
\end{tabular}
\end{center}

We can see that, at wavelengths between $4\Lambda$ and $6\Lambda$, a negative amplitude of a few percent means that a good part of the collisions conserve the momentum. For a gas with several speeds and rates we have a weaker result, for the big times:

\begin{theorem}
Consider an isotropic gas in the relaxation time approximation, in dimension $d\geq2$, with speeds $v_i>0$ and rates $\Gamma_i>0$, and let $\Gamma=\min_i\Gamma_i$. With $E$ being the function in the proof of Theorem 8.1, the equation $E(-\Gamma)=0$ has a unique solution $q_*>0$. We have $T(q,t)>0$ for $t$ big when $q<q_*$, and $T(q,t)$ changes its sign infinitely many times when $q>q_*$.
\end{theorem}

\begin{proof}
At $s=-\Gamma$, with $s$ coming from the right, we have $I_i=m/(qv_i)$ when $\Gamma_i=\Gamma$, and all the functions $I_i$ are decreasing in $q$, going to 0 when $q\to\infty$. Thus $E(-\Gamma)$ increases with $q$, from $-\infty$ to $\sum_ic_i\Gamma_i>0$, which gives the first assertion. By solving the equation, the transform of $T(q,t)$ is:
$$\chi=\sum_ic_iI_i+\frac{B^2}{E}\quad,\quad B=\sum_ic_i\Gamma_iI_i$$
If $q<q_*$ there is a real mode $s_0>-\Gamma$, and since $E$ is strictly increasing the residue of $\chi$ there is positive. By Theorem 8.1 this is the only singularity with $Re(s)>-\Gamma$, so $T(q,t)$ behaves as a positive multiple of $e^{s_0t}$. If $q>q_*$ there are no singularities with $Re(s)>-\Gamma$, and $\chi$ is analytic at $s=-\Gamma$. Let us regroup the phonons having the same speed and rate, and choose $i$ with $\Gamma_i=\Gamma$. The derivative of $\chi$ with respect to $I_i$ is then:
$$\frac{\partial\chi}{\partial I_i}=c_i\left(\frac{E+\Gamma B}{E}\right)^2\quad,\quad E+\Gamma B=\sum_jc_j\Gamma_j\left(1-(\Gamma_j-\Gamma)I_j\right)$$
For $Re(s)\geq-\Gamma$ we have $|(\Gamma_j-\Gamma)I_j|\leq1$, and so the real part of $E+\Gamma B$ is at least the sum of the numbers $c_j\Gamma_j$ with $\Gamma_j=\Gamma$, which is positive. Thus $\chi$ is an invertible fractional linear function of $I_i$, and it is singular at $s=-\Gamma+iqv_i$, because $I_i$ is singular there, while the other $I_j$ can be continued analytically from the right. So, we can conclude by using the theorem of Landau, as before.
\end{proof}

In this result we cannot replace the big times by all the times, and this happens already for 2 speeds, when a small part of the phonons are very slow:

\begin{theorem}
In dimensions $2$ and $3$ there are gases with $2$ speeds and one rate, in the relaxation time approximation, and there are numbers $q<q_*$ such that the amplitude $T(q,t)$ takes negative values.
\end{theorem}

\begin{proof}
We take the rate to be 1, the weights to be $0.01$ and $0.99$, the speeds to be $10^{-5}$ and $1$, and $q=100$. By Theorem 10.2 we have $q_*=m(0.01\cdot10^5+0.99)>1000$. The phonons which have not collided are a part $e^{-t}$ of the total, and their contribution is at most $e^{-t}(0.01+0.99f(qt))$, with $f(x)=J_0(x)$ for $d=2$, and $f(x)=\sin(x)/x$ for $d=3$. The contribution of the others is at most $1-e^{-t}$. For $d=3$ we take $t=3\pi/200$, where $f=-2/(3\pi)$, and we obtain $T(q,t)<-0.14$. For $d=2$ we take $t=\pi/100$, where $f=J_0(\pi)<-0.3$, and we obtain $T(q,t)<-0.24$.
\end{proof}

Thus, when there are several speeds, a negative amplitude at a wavelength which is bigger than the critical one does not prove by itself that some of the collisions conserve the momentum. We will come back to this question at the end of the paper.

\section{Speeds of the phonons in germanium}

We have now all the needed tools for discussing germanium. We need its phonons, and for this purpose we use a model of the type introduced by Weber \cite{web}, with 2 ions and 4 charges per cell, with the charges being without mass, in the middle of the bonds. The forces are the electric ones, springs between neighbors, and a force opposing the bending of the bonds. The program {\tt lattice.py} fits the 5 constants of this model to 8 frequencies measured with neutrons \cite{nne}, and to the elastic constants. The result, in cm$^{-1}$, at the points $\Gamma$, X, L of the zone, is as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
&$\Gamma$&X, TA&X, LA&X, TO&L, TA&L, LA&L, LO&L, TO\\
\hline
measured&304&80&241&276&63&222&245&290\\
\hline
model&315&81&237&270&64&216&239&292\\
\hline
\end{tabular}
\end{center}

So, we have errors of a few percent, which is enough for what we want to do here. Here is the picture of the frequencies, with the measured values as points:

\begin{center}
\begin{tikzpicture}[xscale=3.6,yscale=1.25]
\draw (-1,0)--(1,0) (-1,0)--(-1,3.5) (1,0)--(1,3.5) (-1,3.5)--(1,3.5);
\draw[black!40] (0,0)--(0,3.5);
\foreach \y/\t in {0/0,1/100,2/200,3/300} \draw (-.98,\y)--(-1.02,\y) node[left]{\small \t};
\node at (-1,-.25){\small L};\node at (0,-.25){\small $\Gamma$};\node at (1,-.25){\small X};
\foreach \c in {0,1}{}
\begin{scope}[xscale=-1]
\draw[blue,thick] plot coordinates {(0.010,0.016)(0.040,0.063)(0.070,0.110)(0.100,0.156)(0.130,0.201)(0.160,0.245)(0.190,0.287)(0.220,0.327)(0.250,0.364)(0.280,0.400)(0.310,0.433)(0.340,0.463)(0.370,0.491)(0.400,0.516)(0.430,0.538)(0.460,0.558)(0.490,0.575)(0.520,0.590)(0.550,0.603)(0.580,0.613)(0.610,0.622)(0.640,0.629)(0.670,0.634)(0.700,0.638)(0.730,0.640)(0.760,0.642)(0.790,0.643)(0.820,0.644)(0.850,0.644)(0.880,0.643)(0.910,0.643)(0.940,0.643)(0.970,0.643)(1.000,0.643)};
\draw[magenta,thick] plot coordinates {(0.010,0.029)(0.040,0.116)(0.070,0.203)(0.100,0.290)(0.130,0.375)(0.160,0.461)(0.190,0.545)(0.220,0.628)(0.250,0.710)(0.280,0.791)(0.310,0.870)(0.340,0.948)(0.370,1.024)(0.400,1.098)(0.430,1.171)(0.460,1.242)(0.490,1.312)(0.520,1.380)(0.550,1.446)(0.580,1.510)(0.610,1.572)(0.640,1.633)(0.670,1.692)(0.700,1.749)(0.730,1.805)(0.760,1.859)(0.790,1.910)(0.820,1.960)(0.850,2.007)(0.880,2.052)(0.910,2.092)(0.940,2.126)(0.970,2.151)(1.000,2.160)};
\draw[brown,thick] plot coordinates {(0.010,3.146)(0.040,3.144)(0.070,3.141)(0.100,3.135)(0.130,3.127)(0.160,3.117)(0.190,3.106)(0.220,3.093)(0.250,3.077)(0.280,3.061)(0.310,3.042)(0.340,3.022)(0.370,3.001)(0.400,2.978)(0.430,2.953)(0.460,2.928)(0.490,2.901)(0.520,2.873)(0.550,2.844)(0.580,2.814)(0.610,2.784)(0.640,2.752)(0.670,2.719)(0.700,2.686)(0.730,2.652)(0.760,2.617)(0.790,2.582)(0.820,2.547)(0.850,2.511)(0.880,2.477)(0.910,2.444)(0.940,2.415)(0.970,2.394)(1.000,2.386)};
\draw[brown,thick] plot coordinates {(0.010,3.146)(0.040,3.144)(0.070,3.141)(0.100,3.136)(0.130,3.130)(0.160,3.122)(0.190,3.113)(0.220,3.103)(0.250,3.092)(0.280,3.080)(0.310,3.068)(0.340,3.056)(0.370,3.044)(0.400,3.032)(0.430,3.021)(0.460,3.010)(0.490,2.999)(0.520,2.989)(0.550,2.980)(0.580,2.972)(0.610,2.964)(0.640,2.957)(0.670,2.951)(0.700,2.945)(0.730,2.941)(0.760,2.936)(0.790,2.933)(0.820,2.930)(0.850,2.928)(0.880,2.926)(0.910,2.924)(0.940,2.923)(0.970,2.923)(1.000,2.922)};
\end{scope}
\draw[blue,thick] plot coordinates {(0.010,0.021)(0.040,0.085)(0.070,0.147)(0.100,0.209)(0.130,0.269)(0.160,0.328)(0.190,0.384)(0.220,0.437)(0.250,0.488)(0.280,0.535)(0.310,0.579)(0.340,0.619)(0.370,0.656)(0.400,0.689)(0.430,0.718)(0.460,0.743)(0.490,0.764)(0.520,0.782)(0.550,0.796)(0.580,0.808)(0.610,0.816)(0.640,0.821)(0.670,0.825)(0.700,0.826)(0.730,0.826)(0.760,0.824)(0.790,0.822)(0.820,0.819)(0.850,0.815)(0.880,0.812)(0.910,0.810)(0.940,0.808)(0.970,0.807)(1.000,0.806)};
\draw[magenta,thick] plot coordinates {(0.010,0.030)(0.040,0.120)(0.070,0.209)(0.100,0.299)(0.130,0.387)(0.160,0.475)(0.190,0.562)(0.220,0.648)(0.250,0.733)(0.280,0.817)(0.310,0.899)(0.340,0.980)(0.370,1.060)(0.400,1.138)(0.430,1.214)(0.460,1.289)(0.490,1.362)(0.520,1.434)(0.550,1.504)(0.580,1.572)(0.610,1.639)(0.640,1.704)(0.670,1.768)(0.700,1.829)(0.730,1.890)(0.760,1.949)(0.790,2.006)(0.820,2.062)(0.850,2.116)(0.880,2.169)(0.910,2.220)(0.940,2.270)(0.970,2.318)(1.000,2.365)};
\draw[brown,thick] plot coordinates {(0.010,3.146)(0.040,3.143)(0.070,3.136)(0.100,3.126)(0.130,3.112)(0.160,3.096)(0.190,3.077)(0.220,3.056)(0.250,3.034)(0.280,3.010)(0.310,2.985)(0.340,2.960)(0.370,2.936)(0.400,2.911)(0.430,2.888)(0.460,2.865)(0.490,2.844)(0.520,2.824)(0.550,2.806)(0.580,2.790)(0.610,2.775)(0.640,2.762)(0.670,2.750)(0.700,2.740)(0.730,2.732)(0.760,2.724)(0.790,2.718)(0.820,2.713)(0.850,2.709)(0.880,2.706)(0.910,2.704)(0.940,2.702)(0.970,2.701)(1.000,2.701)};
\draw[brown,thick] plot coordinates {(0.010,3.146)(0.040,3.145)(0.070,3.142)(0.100,3.138)(0.130,3.133)(0.160,3.126)(0.190,3.117)(0.220,3.108)(0.250,3.096)(0.280,3.084)(0.310,3.070)(0.340,3.054)(0.370,3.038)(0.400,3.019)(0.430,3.000)(0.460,2.979)(0.490,2.956)(0.520,2.932)(0.550,2.907)(0.580,2.881)(0.610,2.853)(0.640,2.823)(0.670,2.793)(0.700,2.761)(0.730,2.732)(0.760,2.724)(0.790,2.718)(0.820,2.713)(0.850,2.709)(0.880,2.706)(0.910,2.704)(0.940,2.702)(0.970,2.701)(1.000,2.701)};
\draw[brown,thick] plot coordinates {(0.010,3.146)(0.040,3.143)(0.070,3.136)(0.100,3.126)(0.130,3.112)(0.160,3.096)(0.190,3.077)(0.220,3.056)(0.250,3.034)(0.280,3.010)(0.310,2.985)(0.340,2.960)(0.370,2.936)(0.400,2.911)(0.430,2.888)(0.460,2.865)(0.490,2.844)(0.520,2.824)(0.550,2.806)(0.580,2.790)(0.610,2.775)(0.640,2.762)(0.670,2.750)(0.700,2.740)(0.730,2.727)(0.760,2.692)(0.790,2.656)(0.820,2.619)(0.850,2.580)(0.880,2.540)(0.910,2.498)(0.940,2.455)(0.970,2.411)(1.000,2.365)};
\foreach \p in {(0,3.04),(1,.8),(1,2.41),(1,2.76),(-1,.63),(-1,2.22),(-1,2.45),(-1,2.90)} \fill \p circle(.016 and .046);
\node[blue] at (.6,.55){\small TA};
\node[magenta] at (.45,1.6){\small LA};
\node[brown] at (.35,3.3){\small optical};
\end{tikzpicture}

\smallskip

{\footnotesize Phonons of germanium, in cm$^{-1}$, in the model. The points are the measured values.}
\end{center}

By using a mesh of 41472 modes, refined close to $\Gamma$, the program {\tt phonons.py} computes then the heat capacity, which is 1.69 J/cm$^3$K at 300 K, and the average $\left<v,v\right>$. What matters for us is the speed $\sqrt{\left<v,v\right>}$, for the following reason:

\begin{theorem}
For any crystal, with $\alpha,\tau$ being as in Theorem 2.3, we have
$$\sqrt{\frac{\alpha}{\tau}}\leq\sqrt{\left<v,v\right>}$$
with equality when there is one relaxation rate. More precisely, if the relaxation times which appear in $\mu$ are in an interval $[\tau_1,\tau_2]$, and $r$ is the quotient of the squares of these speeds, then
$$\frac{\tau_2}{\tau_1}\geq\frac{2-r+2\sqrt{1-r}}{r}$$
and the average relaxation time, with respect to $\mu$, is $\alpha/\left<v,v\right>=r\tau$.
\end{theorem}

\begin{proof}
Let $E$ be the average with respect to the probability measure $\mu/\left<v,v\right>$, and set $t=1/\lambda$. We have $\alpha=\left<v,v\right>E(t)$ and $\alpha\tau=\left<v,v\right>E(t^2)$, and so:
$$r=\frac{\alpha}{\tau\left<v,v\right>}=\frac{E(t)^2}{E(t^2)}\leq1$$
We have equality when $t$ is constant on the support of $\mu$, which means $\Omega v=v/\tau$. For the second estimate we use the well-known inequality of Kantorovich, which comes from $E((\tau_2-t)(t-\tau_1))\geq0$, and gives $r\geq4R/(1+R)^2$, with $R=\tau_2/\tau_1$. By solving this inequality we obtain the result. Finally, we have $E(t)=\alpha/\left<v,v\right>=r\tau$, as claimed.
\end{proof}

We can apply this to the values of $\alpha,\tau$ found in \cite{bea}, by fitting the measured delays with the telegraph equation. Here is the result, computed by {\tt speeds.py}:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
temperature (K)&7&15&50&100&300\\
\hline
speed $\sqrt{\alpha/\tau}$ of the fit (m/s)&896&378&318&305&252\\
\hline
bound $\sqrt{\left<v,v\right>}$ (m/s)&1923&1323&1102&1065&999\\
\hline
$r$&0.217&0.082&0.083&0.082&0.064\\
\hline
$\tau_2/\tau_1$ at least&16.3&46.9&45.9&46.7&60.9\\
\hline
$\tau$ of the fit (ps)&4150&4600&3700&2100&500\\
\hline
average relaxation time $r\tau$ (ps)&901&376&309&172&32\\
\hline
\end{tabular}
\end{center}

The model in \cite{bea} is considered to be reliable above 50 K, and between 15 K and 300 K we have $r$ between 6.3\% and 8.4\%. So, the waves are about 3.5 to 4 times slower than the bound. For going further we must assume that $\alpha,\tau$ are those describing the low frequencies, as in Theorem 2.3, which is not automatic for a fit of the delay on a finite range of frequencies. Under this assumption, the extreme relaxation times of the phonons carrying the heat must differ by a factor of about 46 or more. This does not mean that there are many relaxation times, because 2 of them are enough. At 50 K, for instance, the 2 times could be $0.158$ ns and $7.24$ ns, with the second one having only 2.1\% of the mass of $\mu$, but carrying half of the heat. Such a slow part is not excluded by our computations, and in order to see it one must measure $\kappa(s)$ at more frequencies, as in Theorem 4.1.

A constant rate together with the speed 440 m/s in space, as in section 6, whose component in one direction is $440/\sqrt{3}=254$ m/s in quadratic mean, reproduces approximately $\alpha$ and $\tau$ at 300 K, but this is not the speed of the phonons of germanium.

There is one more problem with the time $\tau$, which comes from the long acoustic phonons. Their number below the frequency $\omega$ goes as $\omega^3$, and their rates go to 0, typically as a power of the frequency. In the limit of fine meshes we obtain:

\begin{theorem}
Assume that $\mu$ is such that the part carried by the phonons of frequency close to $\nu$ is $C\nu^2d\nu$ for $\nu$ small, with rates $\Gamma=A\nu^n$, and that the other rates are bounded from below. Then $\alpha$ is finite precisely when $n<3$, and in this case $\tau$ is finite precisely when $n<3/2$. When $3/2<n<3$ we have
$$\kappa(s)=\alpha-K\,s^{3/n-1}+o(s^{3/n-1})$$
for $s\to0$, with $K=\pi CA^{-3/n}/(n\sin(\pi(3/n-1)))$, and so the telegraph equation does not give the first correction to the equation of Fourier.
\end{theorem}

\begin{proof}
We have $\alpha=\int\Gamma^{-1}$ and $\alpha\tau=\int\Gamma^{-2}$, and the integrals of $\nu^{2-n}$ and $\nu^{2-2n}$ at $0$ converge when $n<3$, and when $n<3/2$. For the last assertion, we have $\alpha-\kappa(s)=\int s\,\Gamma^{-1}(\Gamma+s)^{-1}$, and with the change of variables $\nu=(s/A)^{1/n}y$, for $s>0$, the small frequencies contribute with:
$$C\left(\frac{s}{A}\right)^{3/n}\cdot\frac{1}{s}\int_0^\infty\frac{y^2dy}{y^n(y^n+1)}$$
This integral converges for $3/2<n<3$, and can be computed by using the beta function, which gives the constant $K$. The difference between this integral and the true one is an analytic function of $s$ close to $0$, vanishing at $0$, because it involves only rates which are bounded from below. So, it is $O(s)$, which is smaller, because $3/n-1<1$, and the formula holds for any $s$ with $Re(s)\geq0$, by analytic continuation of the exact expression.
\end{proof}

For the usual choice $n=2$, going back to \cite{cal}, the correction is in $\sqrt{s}$, so it is much bigger than what the telegraph equation gives, and as explained in section 6, such long phonons change as well the effect of the surface. So, in practice the time $\tau$ obtained from a fit depends on the range of frequencies which is used.

\section{The delay in germanium}

We can now compute the delay for germanium, without assuming that the wavelengths are long. We use the relaxation time approximation, with the phonons found above, for a face 100 reflecting the phonons as a mirror, heated at depth $l=14.7$ nm. For the rates we take
$$\Gamma(x)=A\omega_x^n+\Gamma_0(x)$$
with $\Gamma_0$ being the isotopic rate from Theorem 5.2, and with $A$ being chosen such that $\alpha$ is the value in \cite{bea}. So, there is no free parameter, apart from the exponent $n$. We use this approximation for the isotopes too, although their collisions do not really exchange energy between different frequencies. We have then, with $b=s+\Gamma$, the following formula, whose proof is similar to that of Theorem 1.3:
$$\chi(q,s)=\left<\frac{b}{b^2+q^2v^2},1\right>+\left<\frac{\Gamma b}{b^2+q^2v^2},1\right>^2\left<\Gamma\cdot\frac{bs+q^2v^2}{b^2+q^2v^2},1\right>^{-1}$$
By using Proposition 6.1, the program {\tt lag.py} gives the following delays, in degrees, compared with those for the equation of Fourier and for the telegraph equation, with the same $\alpha$, $l$, and with the time $\tau$ from \cite{bea}. The results for $n=3$ must be taken with care, because by Theorem 11.2 the diffusivity is infinite in the limit of fine meshes, and so they depend on the mesh. For $n=2$ they are stable, and with the 4 meshes in the program {\tt mesh.py}, the value at 50 K and 100 MHz is between $32.9^\circ$ and $33.2^\circ$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
&$f$ (MHz)&1&10&30&100&200&1000\\
\hline
300 K&Fourier&45.3&45.8&46.4&47.5&48.5&52.3\\
\cline{2-8}
&telegraph&45.2&44.9&43.8&39.3&33.7&28.2\\
\cline{2-8}
&phonons, $n=1$&42.9&40.9&40.0&39.7&40.3&45.9\\
\cline{2-8}
&phonons, $n=2$&41.3&40.4&40.5&41.4&42.6&49.3\\
\cline{2-8}
&phonons, $n=3$&42.1&44.8&47.8&53.0&56.9&67.8\\
\hline
50 K&Fourier&45.1&45.2&45.4&45.8&46.1&47.3\\
\cline{2-8}
&telegraph&44.4&38.7&28.1&13.3&9.4&17.3\\
\cline{2-8}
&phonons, $n=1$&34.8&32.3&31.4&30.9&31.4&38.4\\
\cline{2-8}
&phonons, $n=2$&35.7&34.3&33.6&33.0&33.2&39.1\\
\cline{2-8}
&phonons, $n=3$&39.5&40.1&41.4&44.1&46.4&54.6\\
\hline
\end{tabular}
\end{center}

We can see that the phonons give a delay smaller than $45^\circ$ already at 1 MHz, as suggested by Theorem 6.2, and that for $n=1,2$ it varies slowly after that. For the telegraph equation the decrease starts later, and is much stronger, especially at low temperatures.

These computations are for a heated plane, while in \cite{bea} the heated spot has a radius of 5.5 $\mu$m. In order to take this into account, we use the formula in section 3, in the version for phonons: we replace $\chi(q,s)$ by $\chi(\sqrt{q^2+k^2},s)$, and we integrate over $k$ with the weight $ke^{-k^2R^2/4}$, by assuming that both beams have this radius. For simplifying, we take here the phonons to be isotropic, with the speeds and the rates found before, which changes the delays for the plane by less than $1^\circ$. The program {\tt spot.py} gives then the following delays:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
&$f$ (MHz)&0.1&0.3&1&3&10&30&100&200\\
\hline
300 K&Fourier&14.9&22.7&32.4&39.7&43.9&45.8&47.3&48.4\\
\cline{2-10}
&telegraph&14.9&22.6&32.3&39.4&43.0&43.1&39.1&33.7\\
\cline{2-10}
&phonons, $n=1$&14.3&21.7&30.7&36.7&39.3&39.5&39.6&40.3\\
\cline{2-10}
&phonons, $n=2$&14.4&22.0&30.9&36.6&39.1&40.0&41.2&42.5\\
\hline
50 K&Fourier&4.9&8.2&13.9&21.3&31.1&38.8&43.5&44.9\\
\cline{2-10}
&telegraph&4.8&7.8&12.7&18.3&22.9&21.9&12.9&9.3\\
\cline{2-10}
&phonons, $n=1$&3.3&6.1&11.3&18.2&25.9&29.8&31.2&31.9\\
\cline{2-10}
&phonons, $n=2$&4.0&7.4&13.6&21.3&28.9&32.2&33.1&33.6\\
\hline
\end{tabular}
\end{center}

Thus at low frequencies what we see is the size of the spot, in all the models, and the differences appear at high frequencies. Here is the picture, with $n=2$:

\begin{center}
\begin{tikzpicture}[xscale=1.75,yscale=.95]
\foreach \d/\T in {0/50,4.35/300}{
\begin{scope}[xshift=\d cm]
\draw[->] (5,0)--(8.75,0);
\draw[->] (5,0)--(5,4);
\foreach \x/\t in {5/0.1,6/1,7/10,8/100} \draw (\x,.06)--(\x,-.06) node[below]{\small \t};
\foreach \y/\t in {0/0,1/15,2/30,3/45} \draw (5.04,\y)--(4.96,\y) node[left]{\small $\t^\circ$};
\node at (6.75,3.8){\small \T\ K};
\draw[dotted] (8.301,0)--(8.301,3.6);
\end{scope}}
\draw[brown,thick] plot coordinates {(5.000,0.327)(5.167,0.392)(5.333,0.469)(5.500,0.559)(5.667,0.664)(5.833,0.786)(6.000,0.926)(6.167,1.083)(6.333,1.259)(6.500,1.450)(6.667,1.654)(6.833,1.864)(7.000,2.073)(7.167,2.271)(7.333,2.451)(7.500,2.604)(7.667,2.729)(7.833,2.826)(8.000,2.901)(8.167,2.958)(8.333,3.003)(8.500,3.041)};
\draw[blue,thick] plot coordinates {(5.000,0.319)(5.167,0.380)(5.333,0.451)(5.500,0.533)(5.667,0.627)(5.833,0.733)(6.000,0.849)(6.167,0.975)(6.333,1.106)(6.500,1.236)(6.667,1.358)(6.833,1.460)(7.000,1.529)(7.167,1.553)(7.333,1.527)(7.500,1.443)(7.667,1.292)(7.833,1.078)(8.000,0.861)(8.167,0.699)(8.333,0.610)(8.500,0.597)};
\draw[magenta,very thick] plot coordinates {(5.000,0.269)(5.167,0.334)(5.333,0.413)(5.500,0.509)(5.667,0.623)(5.833,0.756)(6.000,0.908)(6.167,1.077)(6.333,1.258)(6.500,1.444)(6.667,1.625)(6.833,1.788)(7.000,1.925)(7.167,2.030)(7.333,2.103)(7.500,2.151)(7.667,2.179)(7.833,2.196)(8.000,2.209)(8.167,2.224)(8.333,2.249)(8.500,2.288)};
\begin{scope}[xshift=4.35cm]
\draw[brown,thick] plot coordinates {(5.000,0.992)(5.167,1.158)(5.333,1.341)(5.500,1.538)(5.667,1.746)(5.833,1.956)(6.000,2.162)(6.167,2.353)(6.333,2.521)(6.500,2.662)(6.667,2.775)(6.833,2.861)(7.000,2.927)(7.167,2.979)(7.333,3.020)(7.500,3.056)(7.667,3.088)(7.833,3.121)(8.000,3.156)(8.167,3.193)(8.333,3.236)(8.500,3.286)};
\draw[blue,thick] plot coordinates {(5.000,0.991)(5.167,1.157)(5.333,1.339)(5.500,1.536)(5.667,1.742)(5.833,1.951)(6.000,2.154)(6.167,2.342)(6.333,2.507)(6.500,2.642)(6.667,2.746)(6.833,2.820)(7.000,2.868)(7.167,2.892)(7.333,2.894)(7.500,2.872)(7.667,2.821)(7.833,2.735)(8.000,2.605)(8.167,2.423)(8.333,2.198)(8.500,1.964)};
\draw[magenta,very thick] plot coordinates {(5.000,0.958)(5.167,1.121)(5.333,1.300)(5.500,1.490)(5.667,1.686)(5.833,1.879)(6.000,2.060)(6.167,2.219)(6.333,2.350)(6.500,2.451)(6.667,2.524)(6.833,2.574)(7.000,2.608)(7.167,2.632)(7.333,2.651)(7.500,2.668)(7.667,2.687)(7.833,2.712)(8.000,2.744)(8.167,2.788)(8.333,2.847)(8.500,2.924)};
\end{scope}
\node[blue] at (7.15,1.1){\small telegraph};
\node[magenta] at (7.9,1.8){\small phonons};
\node[brown] at (6.95,2.55){\small Fourier};
\end{tikzpicture}

\smallskip

{\footnotesize Delay in germanium, for the heated spot, with $f$ in MHz. The experiments stop at the dotted line.}
\end{center}

So, even for the true size of the spot, the difference at 50 K and 100 MHz is between $33^\circ$ and $13^\circ$, with $n=2$. These are the predictions of 2 models, for the temperature of the surface. The light which measures the temperature enters too inside the crystal, and with the depths 15.3 nm for the heating and 19.1 nm for the measurement, both models being averaged over this latter depth, we obtain $37.1^\circ$ and $14.6^\circ$ for the plane, and $36.8^\circ$ and $14.2^\circ$ for the spot. So, the difference between the models remains the same, although a true model of the optical detection would be needed for a comparison with the measurements. See \cite{hzh} for a discussion of the data at 50 K. If at this temperature the measured delay follows indeed the fit, then something is missing in the simplest theory of phonons with a mirror surface, be it in the collisions, in the surface, or in the way the light is absorbed. As a general conclusion, this is the kind of information which should be extracted from such experiments, rather than an answer by yes or no to the question of second sound.

Here are some questions, that we believe to be of interest:

\begin{question}
What are the gases for which the length $\xi$ is positive, for a rough surface, and for any depth?
\end{question}

By Theorem 7.3 this is true for the gas with one speed and one rate, and by Theorem 7.4 it is not true for all the crystals. In the relaxation time approximation there are also finite counterexamples, and for instance with 6 modes, having on $\{v>0\}$ weights proportional to $8,50,2000$, velocities $8,2,0.025$ and rates $8,200,0.0005$, for $l=20$ and $p=0$ we have $\xi=-0.00013$, while for the mirror $\xi=0.0017$. But we do not know what happens for the isotropic gases, with several speeds and rates. The true surface of germanium, which is oxidized, is probably closer to a rough surface than to a mirror, for the phonons having short wavelengths. There are also other types of rough surfaces, for instance those preserving the energy of each phonon.

\begin{question}
What is the part $\rho$ of the normal collisions in germanium, as seen by the heat current, depending on the temperature and on the isotopes?
\end{question}

The definition of $\rho$ itself is a part of the question, when there are several speeds and rates. The critical wavelength in Theorem 10.1 gives a possible definition, which can be used in practice. According to \cite{sea}, pure crystals should reach the regime dominated by normal collisions between 10 K and 20 K. Crystals with 99.99\% of the isotope 70 exist \cite{apa}, \cite{oea}, and the maximum of their conductivity is about 10 times bigger than for natural germanium. So, gratings on such crystals, with wavelengths of a few mean free paths, are a natural place for searching the waves.

\begin{question}
Consider an isotropic gas in dimension $d\geq2$, in the relaxation time approximation, with several speeds and with one rate $\gamma$. Is it true that $T(q,t)\geq e^{-\gamma t}$ for any $t\geq0$, when $\lambda\geq2\pi\Lambda/m$, with $\Lambda$ being the longest mean free path?
\end{question}

For one speed this is true, by Theorem 10.1 with $\rho=0$. The program {\tt dimension.py} finds no counterexample, among 400 random gases of dimension 2 and 3, with up to 4 speeds. With several rates this fails, but the negative values that we found are small. In germanium there is no smallest rate, because of the long phonons, and it would be interesting to compute the amplitudes of the gratings for the phonons found in section 11, with normal collisions added.

\end{document}